\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\hypersetup{pdftitle={Six-vertex phases at interior slopes: uniqueness at irrational slopes for Delta < 1/2 and at every interior slope for 0 <= Delta < 1/2},pdfauthor={Yan Ru Pei},pdfkeywords={six-vertex model, height function, gradient Gibbs measures, slope, uniqueness, cluster swapping, height offset}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\MM}{\mathbb M}
\newcommand{\Diag}{\mathfrak D}
\newcommand{\ind}[1]{\mathbf 1\{#1\}}
\newcommand{\SFE}{\operatorname{SFE}}
\newcommand{\dd}{\mathrm d}
\newcommand{\om}{\bar\omega}
\newcommand{\Om}{\bar\Omega}
\newcommand{\gb}{\bar\gamma}
\newcommand{\mub}{\bar\mu}
\newcommand{\rhob}{\bar\rho}
\newcommand{\Psh}{\Pp^{\sharp}}
\newcommand{\Ebar}{\mathcal E}

\newcommand{\paperdoi}{10.5281/zenodo.24194979}
\newcommand{\sa}{\mathsf a}
\newcommand{\sfh}{\mathsf h}
\newcommand{\XX}{\mathbb X}
\newcommand{\lel}{\preccurlyeq}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\law}{\operatorname{law}}
\newcommand{\FE}{\mathrm{FE}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cM}{\mathcal M}
\newcommand{\cS}{\mathcal S}
\newcommand{\cA}{\mathcal A}
\newcommand{\cX}{\mathcal X}
\newcommand{\cG}{\mathcal G}
\newcommand{\fd}{\mathfrak d}
\newcommand{\Tri}{\mathfrak T}
\newcommand{\qf}{\mathfrak q}
\newcommand{\PP}{\mathbf P}
\newcommand{\Ex}{\mathrm{Ex}}
\newcommand{\EZZ}{E_{\Z\Z}}
\newcommand{\Etop}{E_{\mathrm{top}}}
\newcommand{\Ebot}{E_{\mathrm{bot}}}
\newcommand{\Ecross}{E_{\times}}
\newcommand{\pr}{\mathrm{pr}}
\newcommand{\tr}{\mathrm{tr}}

\title{Six-vertex phases at interior slopes:\\
uniqueness at irrational slopes for $\Delta<\frac12$\\ and at every interior slope for $0\le\Delta<\frac12$}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/\paperdoi}{doi:\paperdoi}}

\begin{document}
\maketitle

\begin{abstract}
For the six-vertex model with $a=b=1$ and $c>1$ ($\Delta<\frac12$) we study phases, the gradient Gibbs
measures invariant and ergodic under translations of $\Z^2$, at interior slopes. For every $c>1$,
including the antiferroelectric regime $c>2$, there is exactly one phase at every slope with an irrational
coordinate. For $1<c\le\sqrt2$ ($0\le\Delta<\frac12$) the same holds at every rational slope, where the
phase is also rough and extremal; so in that range every interior slope has exactly one phase. At the
free-fermion point $c=\sqrt2$ ($\Delta=0$) these statements are expected to follow from results on domino
tilings, and are not claimed as new there. For every $c>1$ and rational slope we show that a smooth phase
is determined by one height-offset class, and describe its extremal components.

These are six-vertex forms of Sheffield's results for convex nearest-neighbour potentials. His proofs do
not apply: for $c\ne1$ the weights couple faces across the diagonals of each vertex, and the model is his
example showing that his planar uniqueness theorem does not extend beyond nearest neighbours. Our work at
slope zero adapted his cluster swapping to this interaction. The steps beyond that work are a Legendre
tilt; a single infinite cluster swap, showing that the difference of two independent samples has no level
with infinite clusters of both signs; a comparison of extremal components through their height offsets;
and, for $c\le\sqrt2$, a coupling of the residual energies at two adjacent levels that keeps two clusters
from crossing in a planar triangulation, so that Sheffield's non-coexistence theorem, in the form of
Duminil-Copin, Raoufi and Tassion, applies. We explain why the coupling stops at $c=\sqrt2$. For
$\sqrt2<c\le2$ uniqueness at the rational slopes other than zero, and for $c>2$ uniqueness at every
rational slope, remain open; for $c>2$ there is a smooth phase of slope zero.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question}

The six-vertex model on $\Z^2$ assigns an arrow to every edge so that each vertex has two incoming
and two outgoing arrows. We take the weights $a=b=1$ and $c>0$: a vertex has weight $c$ if its two
horizontal arrows both point into it or both point out of it, and weight $1$ otherwise. We write
$\Delta:=1-c^2/2$, so that $c>1$ is $\Delta<\frac12$ and $1<c\le\sqrt2$ is $0\le\Delta<\frac12$. An arrow
configuration has a \emph{height function} $h$ on the faces of $\Z^2$, defined up to an additive constant:
adjacent faces differ by $1$, and the face to the left of an arrow is the higher one.

A probability measure on arrow configurations is a \emph{gradient Gibbs measure} of the six-vertex
model if, for every finite set $\Lambda$ of faces, the conditional law of the heights on $\Lambda$ given the
heights off $\Lambda$ is the six-vertex weight restricted to the admissible fillings
(Section~\ref{sec:setting}; this is Sheffield's notion~\cite{Sheffield} for the six-vertex potential). Such
a measure is \emph{smooth} if it is the gradient law of a Gibbs measure on heights, and \emph{rough}
otherwise \cite[p.~10]{Sheffield}. We call a gradient Gibbs measure that is invariant and ergodic under
the translations of $\Z^2$ a \emph{phase}.

A measure that is invariant under translations has a vector of mean height increments
$s=(\E[h(e_1)-h(0)],\E[h(e_2)-h(0)])\in[-1,1]^2$. We fix the parity $h(x)\equiv x_1+x_2\pmod2$ and work
with $\psi(x):=(h(x)+x_1+x_2)/2$, whose increments along $e_1$ and $e_2$ lie in $\{0,1\}$. The
\emph{slope} of a translation-invariant measure is, throughout this paper,
\[
u:=\bigl(\E[\psi(e_1)-\psi(0)],\ \E[\psi(e_2)-\psi(0)]\bigr)=\tfrac12\bigl(s+(1,1)\bigr)\in[0,1]^2 .
\]
The \emph{interior slopes} are the $u\in(0,1)^2$, that is $|s_1|,|s_2|<1$; the slope called zero in height
coordinates is $u=(\frac12,\frac12)$; and $u$ is rational exactly when $s$ is.

For convex nearest-neighbour potentials with integer heights on $\Z^2$, Sheffield's \emph{Random
Surfaces}~\cite{Sheffield} shows that the phase of every interior slope is unique
\cite[Theorem~9.1.1 and Corollary~9.1.2]{Sheffield}. For $c\ne1$ the six-vertex model is not of this
form: its weight couples faces across the two diagonals of each vertex, and it is the example by which
Sheffield shows that his planar theorem does not extend beyond nearest neighbours
\cite[Section~8.8, last paragraph]{Sheffield}. He asks what can be said about gradient phases beyond
nearest neighbours \cite[Section~10.4.3]{Sheffield}; Section~\ref{subsec:context} gives the details.

In \cite[Theorem~1.2]{P26} we proved that for $1<c\le2$ there is exactly one phase of slope
$(\frac12,\frac12)$, the plane measure of Duminil-Copin, Kozlowski, Lammers and
Manolescu~\cite{DKLM}. This paper treats the other interior slopes: those with an irrational coordinate
for every $c>1$, including $c>2$, and all of them for $1<c\le\sqrt2$; for every $c>1$ it also describes
the smooth phases that a rational slope can carry.

\subsection{Main results}\label{subsec:results}

\begin{theorem}[Irrational slopes]\label{thm:irrational}
Let $a=b=1$ and $c>1$, and let $u\in(0,1)^2$ have at least one irrational coordinate. Then there is
exactly one phase of slope $u$.
\end{theorem}

The range of Theorem~\ref{thm:irrational} includes $c>2$, where at the slope $(\frac12,\frac12)$ the height
function is localised by a theorem of Glazman and Peled~\cite{GlazmanPeled} and roughness fails
(Section~\ref{sec:limits}). Theorem~\ref{thm:irrational} does not say whether the phase of an irrational
slope is rough.

A gradient Gibbs measure is \emph{extremal} if it is not a mixture of two different gradient Gibbs
measures.

\begin{theorem}[Rational slopes for $1<c\le\sqrt2$]\label{thm:rational}
Let $a=b=1$ and $1<c\le\sqrt2$, and let $u\in(0,1)^2\cap\Q^2$. Then no phase of slope $u$ is smooth. Hence
there is exactly one phase of slope $u$, it is rough, and it is extremal.
\end{theorem}

\begin{corollary}[Every interior slope]\label{cor:all}
Let $a=b=1$. For $1<c\le\sqrt2$ and every $u\in(0,1)^2$ there is exactly one phase of slope $u$. For every
$c>1$ this holds at every $u\in(0,1)^2$ with an irrational coordinate, and for $1<c\le2$ at
$u=(\frac12,\frac12)$ \cite[Theorem~1.2]{P26}.
\end{corollary}

For $c>\sqrt2$ we do not decide whether smooth phases exist at rational slopes other than
$(\frac12,\frac12)$, but we reduce the possible phases to a one-parameter family. To state this, write
$\nu\lel\nu'$ for two probability measures on height functions if $\nu(f)\le\nu'(f)$ for every bounded
increasing function $f$ of the heights on finitely many faces, write $\nu+k$ for the law of $\psi+k$ when
$\psi$ has law $\nu$, and write $\theta_v$ for the translation by $v\in\Z^2$. Every Gibbs measure on heights
is a mixture of extremal ones in a unique way (\cite[Lemma~3.2.4]{Sheffield}, from \cite{Georgii}); we call
the measures in this mixture its \emph{extremal components}. An extremal Gibbs measure $\nu$ on heights
has a finite mean profile $m_\nu(x):=\nu(\psi(x))$ (Lemma~\ref{lem:logconcave}), and if $m_\nu$ stays at
bounded distance from the plane $x\mapsto u\cdot x$, its \emph{offset} is
\[
a(\nu):=\liminf_{N\to\infty}\frac1{|\Lambda_N|}\sum_{x\in\Lambda_N}\bigl(m_\nu(x)-u\cdot x\bigr),\qquad \Lambda_N:=[-N,N]^2 .
\]
For a smooth phase $\mu$ of slope $u$, the extremal components of a Gibbs measure on heights with
gradient law $\mu$ have such profiles, and the law of $a(\nu)$ modulo $1$ depends only on $\mu$; it is the
\emph{spectrum} $\Spec(\mu)$, a probability measure on $\R/\Z$ (Definition~\ref{def:spectrum}). This is
Sheffield's height offset spectrum \cite[Section~8.7]{Sheffield}.

\begin{theorem}[Rational slopes: classification by one offset class]\label{thm:structure}
Let $a=b=1$ and $c>1$, let $u\in(0,1)^2\cap\Q^2$, and let $n\ge2$ be the order of the finite group
$G_u:=\{u\cdot v\bmod1:\ v\in\Z^2\}\subset\R/\Z$. Every smooth phase $\mu$ of slope $u$ has a spectrum
$\Spec(\mu)$ that is the uniform measure on one coset $t_\mu+G_u$, $t_\mu\in[0,1/n)$. Two smooth
phases of slope $u$ with the same $t_\mu$ are equal. A smooth phase has exactly $n$ extremal components
modulo vertical shifts, one for each element of the coset; they are Gibbs measures on heights
$\nu^{(t)}$, $t\in t_\mu+\frac1n\Z$, with $\nu^{(t+1)}=\nu^{(t)}+1$, $\nu^{(t)}\lel\nu^{(t')}$ for $t\le t'$, and
$\theta_v\nu^{(t)}=\nu^{(t+u\cdot v)}$ for $v\in\Z^2$.
\end{theorem}

Here $\nu^{(t)}$ is the component of offset $t$. Theorem~\ref{thm:structure} does not say whether a smooth
phase of a given rational slope exists, or which classes $t_\mu$ occur. For $c>2$ and $u=(\frac12,\frac12)$
there is one, with $n=2$ (Section~\ref{sec:limits}).

All three theorems rest on the following dichotomy, which holds for every $c>1$ at every interior slope.

\begin{theorem}[Smooth or unique]\label{thm:dichotomy}
Let $a=b=1$, $c>1$ and $u\in(0,1)^2$.
\begin{enumerate}
\item[(i)] Two distinct phases of slope $u$ are both smooth.
\item[(ii)] A rough phase of slope $u$ is the only phase of slope $u$, and it is extremal among gradient
Gibbs measures.
\item[(iii)] If $\mu_1,\mu_2$ are smooth phases of slope $u$, possibly equal, and $\mu_1',\mu_2'$ are Gibbs
measures on heights with these gradient laws, then for almost every pair $(\nu_1,\nu_2)$ of extremal
components of $\mu_1'$ and $\mu_2'$, chosen independently, there is $k\in\Z$ with
\[
\nu_1+k\ \lel\ \nu_2\ \lel\ \nu_1+k+1 .
\]
\end{enumerate}
\end{theorem}

In (iii), ``almost every pair'' refers to the product $w_1\otimes w_2$ of the extremal decompositions of
$\mu_1'$ and $\mu_2'$. Part~(i) at $u=(\frac12,\frac12)$ is \cite[Theorem~1.4]{P26}. Parts~(i) and~(ii)
reduce uniqueness at a slope to the exclusion of smooth phases there, and part~(iii) is what makes the
offsets of Theorem~\ref{thm:structure} comparable. Theorem~\ref{thm:dichotomy} is in turn derived from a
statement about the difference of two independent samples (Theorem~\ref{thm:levels}, stated in
Section~\ref{subsec:levels} once the clusters are defined): for two phases of the same interior slope,
possibly equal, almost surely no level carries infinite clusters of both signs.

\subsection{Sheffield's theory, and the zero-slope paper}\label{subsec:context}

Sheffield~\cite{Sheffield} classifies the gradient phases of \emph{simply attractive} potentials: convex
gradient potentials between nearest neighbours. For the six-vertex
potential, which is a perturbation of such a potential \cite[Proposition~2.2]{P26}, the phases of an
interior slope in our sense are his \emph{minimal gradient phases}, the ergodic gradient Gibbs measures
that minimise the specific free energy among the measures of their slope
\cite[Theorem~6.3.1]{Sheffield}. His classification has two parts.
\begin{itemize}
\item \emph{Chapter~8, in every dimension.} By cluster swapping, two distinct minimal gradient phases of
one slope are smooth and ordered as in Theorem~\ref{thm:dichotomy}(iii)
\cite[Theorems~8.6.1 and~8.6.3]{Sheffield} (our Theorem~\ref{thm:levels}); a rough one is unique and
extremal \cite[Lemma~8.7.1]{Sheffield} (Theorem~\ref{thm:dichotomy}(ii)); a smooth one is determined by
its slope and its height offset spectrum \cite[Theorem~8.7.5]{Sheffield}, which is Lebesgue measure at
slopes with an irrational coordinate, so that the phase is unique there \cite[Corollary~8.7.6]{Sheffield}
(Theorem~\ref{thm:irrational}), and is uniform on a coset of a finite group at rational slopes
\cite[Corollary~8.7.7 and Theorem~8.7.9]{Sheffield} (Theorem~\ref{thm:structure}).
\item \emph{Chapter~9, for integer heights in dimension two.} By a planar argument the spectrum is
a point mass, so the phase of every slope is unique and extremal, and it is rough unless the slope lies
in the dual lattice of the group of translations \cite[Theorem~9.1.1 and Corollary~9.1.2]{Sheffield}.
\end{itemize}
For $c\ne1$ the six-vertex model is not of this form: in height coordinates its weight is an interaction
across the two diagonals of each vertex, and no nearest-neighbour potential has the same specification
\cite[Proposition~2.3]{P26}. Sheffield's planar example in \cite[Section~8.8, last paragraph]{Sheffield}
has heights that differ by $\frac12$ between adjacent sites and an energy $C$ for every pair of diagonally
adjacent sites with different heights; after doubling the heights this is the six-vertex model with
$a=b=1$ and $c=e^{C}$ (compare \cite[Lemma~2.1]{P26}). For large $C$ he sketches a Peierls argument for two
distinct phases of slope zero with respect to the sublattice $2\Z^2$; Glazman and Peled prove
localisation for every $c>2$ \cite[Theorem~2]{GlazmanPeled}.

For this potential the results above give the following picture.
\begin{itemize}
\item \emph{The non-planar part extends, for every $c>1$ and every interior slope}, as indicated in
parentheses above.
\item \emph{The planar part extends for $1<c\le\sqrt2$ at rational slopes} (Theorem~\ref{thm:rational}),
and it cannot extend to every $c>1$, because of the smooth phase at $(\frac12,\frac12)$ for $c>2$. With the
translations of $\Z^2$ acting on $\psi$, the dual lattice is $\Z^2$ and contains no interior slope
(Section~\ref{subsec:lattices}), so Theorem~\ref{thm:rational} is the full analogue of
\cite[Corollary~9.1.2]{Sheffield} at rational slopes: every phase is rough.
\end{itemize}

\emph{The zero-slope paper.} The swaps of \cite{P26} act on pairs of height functions with
\emph{residual energies} on the diagonals, in the spirit of the Edwards--Sokal
coupling~\cite{EdwardsSokal}, and their analysis there does not involve the slope (Section~\ref{sec:setting}).
The slope entered \cite{P26} at two points, both in the treatment of the case in which every level
carries infinite clusters of both signs: the symmetry $h\mapsto-h$, which makes a phase of slope
$(\frac12,\frac12)$ a global maximiser of the pressure, and the sublinear growth of the heights. Both are
replaced here (Section~\ref{sec:tilt}). Beyond that, \cite[Theorem~1.4]{P26} stops at ``two distinct phases
are both smooth'', which is Theorem~\ref{thm:dichotomy}(i) at one slope; Theorem~\ref{thm:levels} is
stronger, and it also covers two samples of the same phase. With the roughness of the plane measure
for $1\le c\le2$ \cite[Theorem~1.5]{P26}, which rests on the spin representation in the form of
\cite[Section~14]{DKLM}, Theorem~\ref{thm:dichotomy}(ii) gives \cite[Theorem~1.2]{P26} again
(Remark~\ref{rem:zero}).

\subsection{Other earlier results on the phases of the six-vertex model}\label{subsec:earlier}

\emph{The points $c=1$ and $c=\sqrt2$.} At $c=1$ the model is the uniform measure on graph
homomorphisms, a nearest-neighbour simply attractive model \cite[Proposition~2.3]{P26}, and the
statements above are contained in \cite[Theorem~9.1.1 and Corollary~9.1.2]{Sheffield}; we assume $c>1$
throughout. At $c=\sqrt2$, that is $\Delta=0$, the model is at its
free-fermion point: its configurations correspond, one to many, to dimer configurations of the square
lattice, in such a way that the height functions correspond (Ferrari and Spohn~\cite{FerrariSpohn};
Giuliani, Mastropietro and Toninelli \cite[Section~2.3]{GMT}). For dimers on periodic bipartite planar
graphs the ergodic gradient Gibbs measure of every interior slope is unique and extremal
\cite[Theorem~9.1.1]{Sheffield}, \cite[Theorem~2.1]{KOS}, and for uniform domino tilings it is rough,
since there are no gaseous phases \cite[Theorems~4.1 and~5.3]{KOS}. We have not found the corresponding statement
for the Gibbs measures of the six-vertex model in the literature, but we expect that it can be derived
from the dimer results through this correspondence, and we do not regard the case $c=\sqrt2$ as new.
So the content of Theorem~\ref{thm:rational} is the range $1<c<\sqrt2$, and that of
Theorem~\ref{thm:irrational} the range $c\ne\sqrt2$; the same remark applies to \cite[Theorem~1.2]{P26}
at $c=\sqrt2$. The proofs below do not use the dimer correspondence.

\emph{Near $c=\sqrt2$.} For weights in a neighbourhood of the free-fermion point whose size may depend on
the tilt, Giuliani, Mastropietro and Toninelli prove that the torus measures of the interacting dimer model that is
equivalent to the six-vertex model converge, at a nonzero tilt of the height function as well, and that
the height covariances are logarithmic \cite[Theorems~1 and~2]{GMT}. Uniqueness and the classification
of the Gibbs measures are not addressed there.

\emph{Expectations.} That for $1\le c\le2$ the height function with boundary conditions of an interior
slope should converge to a unique infinite-volume measure, and delocalise logarithmically, is stated
as an expectation by Duminil-Copin, Karrila, Manolescu and Oulamara
\cite[Section~1, ``Sloped boundary conditions'']{DKMO}. Aggarwal records the prediction that for
$-1<\Delta<1$ every interior slope admits a pure state and that all pure states are liquid or frozen
\cite[p.~3]{Aggarwal}; for $0\le\Delta<\frac12$, Theorem~\ref{thm:rational} and Corollary~\ref{cor:all}
confirm this at rational interior slopes, while roughness at irrational slopes remains open.

\emph{Planarity.} Chandgotia, Peled, Sheffield and Tassy observe that Sheffield's uniqueness results
apply to convex nearest-neighbour difference potentials on planar lattices, that the six-vertex model
can be described by convex difference potentials when $\max(a,b)\le c$, and that the graph of its
interactions is planar when $a=c$ or $b=c$ \cite[Section~8, remark~(5)]{CPST}. The weights $a=b=1<c$
are in the convex case, but the interaction acts across both diagonals of every vertex
\cite[Proposition~2.3]{P26}, so this remark does not cover them.

\emph{What needs a new argument.} Results of Sheffield's Chapter~8 have been invoked for the six-vertex
model with $c\ne1$, by reference to \cite{Sheffield} and without a proof for this model: for uniqueness
and extremality of the zero-slope phase in \cite{DKLM} (remark after (6)) and \cite[Section~2.1]{Ryan},
through \cite[Lemma~8.7.1]{Sheffield}; in the remark after \cite[Theorem~13.16]{LammersTassy}, which
states that the potential can be written as a simply attractive one; and in the remark after
\cite[Theorem~2]{GlazmanPeled}. Sheffield's proofs are written for nearest-neighbour potentials, and for
$c\ne1$ no nearest-neighbour potential has the six-vertex specification \cite[Proposition~2.3]{P26}. The
diagonal interaction requires new arguments at the following points: the swap itself, in which clusters must be
joined across saddles and the cut diagonals paid for by residual energies \cite[Section~3]{P26}; the
step from minimal free energy to the Gibbs property, where the image of a swap carries residual
energies and a hard constraint between the two copies (\cite[Section~4]{P26} and Lemma~\ref{lem:FEmap});
the infinite swap, which has to be applied to a measure that is not a product
(Section~\ref{sec:swap}); and the offsets, which must be measurable functions of the configuration and
are compared here without a limit of conditioned measures (Sections~\ref{sec:offsets}
and~\ref{sec:rationalstructure}).

\subsection{Ideas of the proofs}\label{subsec:ideas}

\begin{figure}[tp]
\centering
\newcommand*{\rmloc}[1]{\\[1pt]{\color{black!65}#1}}%
\begin{NoHyper}%
\begin{tikzpicture}[
  x=1cm, y=1cm, font=\footnotesize,
  >={Stealth[length=1.6mm,width=1.2mm]},
  thmlook/.style={fill=black!80, draw=black, line width=0.8pt},
  ourslook/.style={rounded corners=1.3mm, fill=black!14, draw=black, line width=0.6pt},
  knownlook/.style={fill=white, draw=black, line width=0.5pt},
  adaptlook/.style={fill=white, draw=black, line width=0.5pt,
    path picture={\draw[black, line width=0.5pt]
      ([shift={(1.7pt,1.7pt)}]path picture bounding box.south west) rectangle
      ([shift={(-1.7pt,-1.7pt)}]path picture bounding box.north east);}},
  box/.style={rectangle, align=flush center, text width=4.45cm, inner xsep=2pt, inner ysep=3pt, minimum height=1.05cm},
  thm/.style={box, thmlook, text=white, font=\footnotesize\bfseries},
  ours/.style={box, ourslook},
  known/.style={box, knownlook},
  adapt/.style={box, adaptlook, inner xsep=3.2pt, inner ysep=4.2pt},
  sw/.style={rectangle, minimum width=0.6cm, minimum height=0.34cm, inner sep=0pt},
  lg/.style={anchor=west, inner sep=2pt, text height=1.6ex, text depth=0.3ex},
  use/.style={->, line width=0.5pt, draw=black!80},
]
\node[thm] (TI) at (2.3,0) {Theorem~\ref{thm:irrational}\\ irrational slopes, $c>1$:\\ exactly one phase};
\node[thm] (TS) at (7.5,0) {Theorem~\ref{thm:structure}\\ rational slopes, $c>1$:\\ one offset class};
\node[thm] (TR) at (12.7,0) {Theorem~\ref{thm:rational}\\ rational slopes, $c\le\sqrt2$:\\ no smooth phase};
\node[ours] (IL) at (2.3,-2.2) {Interlacing of the means\\ over components\rmloc{Section~\ref{subsec:irrationalproof}}};
\node[ours] (EO) at (7.5,-2.2) {Equal offsets force\\ equal components\rmloc{Lemma~\ref{lem:equaloffsets}}};
\node[ours] (PL) at (12.7,-2.2) {Coupling of two levels; site\\ configuration on $\Tri$\rmloc{Lemmas~\ref{lem:Gamma}--\ref{lem:bond}}};
\node[adapt] (SP) at (4.9,-4.4) {Offsets and spectrum;\\ measurable lift\rmloc{Section~\ref{sec:offsets}; \cite[Section~8.7]{Sheffield}}};
\node[known] (NC) at (12.7,-4.4) {Non-coexistence; FKG\rmloc{\cite[Theorem~1.5]{DRT}; \cite{FKG}}};
\node[thm] (DI) at (7.5,-6.5) {Theorem~\ref{thm:dichotomy}\\ smooth or unique};
\node[adapt] (LV) at (7.5,-8.5) {Theorem~\ref{thm:levels}: no level with\\ infinite clusters of both signs\rmloc{\cite[Theorem~8.6.3]{Sheffield}}};
\node[adapt] (FO) at (2.3,-10.7) {The fold at an\\ interior slope\rmloc{Proposition~\ref{prop:fold}; \cite{P26}}};
\node[adapt] (FE) at (7.5,-10.7) {Tilt; weight-preserving\\ maps give Gibbs measures\rmloc{Lemmas~\ref{lem:tilt}, \ref{lem:FEmap}}};
\node[adapt] (SW) at (12.7,-10.7) {Infinite swap; uniqueness\\ of the infinite cluster\rmloc{Section~\ref{sec:swap}; \cite[Section~8.6.2]{Sheffield}}};
\node[known] (PZ) at (2.3,-12.9) {Swaps with residual\\ energies; case distinction\rmloc{\cite[Sections~3, 4]{P26}}};
\node[known] (VP) at (7.5,-12.9) {Variational principle;\\ Lanford--Ruelle for subshifts\rmloc{\cite[Theorem~6.3.1]{Sheffield}; \cite{BGMT}}};
\node[known] (BK) at (12.7,-12.9) {Burton--Keane\rmloc{\cite{BurtonKeane}}};
\draw[use] (PZ) -- (FO);
\draw[use] (VP) -- (FE);
\draw[use] (BK) -- (SW);
\draw[use] (FE) -- (FO);
\draw[use] (FE) -- (SW);
\draw[use] (FO.north) -- (LV.south west);
\draw[use] (SW.north) -- (LV.south east);
\draw[use] (LV) -- (DI);
\draw[use] (DI.north west) -- (SP.south);
\draw[use] (SP.north west) -- (IL.south);
\draw[use] (SP.north east) -- (EO.south);
\draw[use] (IL) -- (TI);
\draw[use] (EO) -- (TS);
\draw[use] (TS.south east) -- (PL.north west);
\draw[use] (NC) -- (PL);
\draw[use] (PL) -- (TR);
\node[sw, thmlook] (g1) at (0.5,-14.5) {}; \node[lg] at (g1.east) {main theorem};
\node[sw, ourslook, rounded corners=0.6mm] (g2) at (3.9,-14.5) {}; \node[lg] at (g2.east) {new here};
\node[sw, adaptlook] (g4) at (6.6,-14.5) {}; \node[lg] at (g4.east) {existing argument, extended};
\node[sw, knownlook] (g5) at (11.9,-14.5) {}; \node[lg] at (g5.east) {existing result};
\end{tikzpicture}%
\end{NoHyper}
\caption{The structure of the proofs. Read from the bottom up: an arrow means that its source is used
to prove its target; only the main dependencies are drawn. In particular the swaps of \cite{P26} are
used in every box, Theorem~\ref{thm:dichotomy} is also used directly in the three shaded boxes and in
the last step of Theorem~\ref{thm:rational}, and the existence of phases
(Lemma~\ref{lem:existence}) is not shown. Box styles give provenance, and grey labels give sources and
where each item is proved; the results of Sheffield that are extended are listed in
Section~\ref{subsec:context}.}
\label{fig:roadmap}
\end{figure}

Figure~\ref{fig:roadmap} shows the dependencies. Throughout, two phases $\mu_1,\mu_2$ of slope $u$ are
compared through independent samples $\psi_1,\psi_2$, their difference $D=\psi_2-\psi_1$, and an
independent field of geometric residual energies on the diagonals. For a level $\ell\in\Z$, the faces
with $D\ne\ell$ are grouped into plus and minus clusters, joined by nearest-neighbour steps and by the
\emph{open bridges} of \cite{P26}; exchanging the two samples on a union of clusters, with the level
shift $\ell$, preserves the joint weight (Section~\ref{subsec:swaps}).

\emph{The tilt (Section~\ref{sec:tilt}).} A map of pairs that preserves the joint weight and can be undone
on a box from boundary data of the order of the perimeter does not change the free energy per face. In
\cite{P26} this made the image of the pair a maximiser of the pressure, hence a Gibbs measure by the
Lanford--Ruelle theorem for subshifts of finite type of Barbieri, G\'omez, Marcus and
Taati~\cite{BGMT}. At a general slope a phase maximises the pressure only among measures of its own
slope. We take a supergradient $\lambda$ at $u$ of the concave function that gives the maximal pressure
at each slope; a phase of slope $u$ then maximises the tilted pressure $P-\lambda\cdot S$ among all
translation-invariant measures (Lemma~\ref{lem:tilt}). The tilt is a function of the gradient of
$\psi_1+\psi_2$, which every swap preserves, and inside a box with fixed exterior it telescopes to a
constant, so the Gibbs kernel is not affected. The outcome is a general statement, Lemma~\ref{lem:FEmap}:
the image of a conditioned product of two phases under such a map is a Gibbs measure with independent
residual energies. The growth condition is replaced by linear growth with speed $|s_j|<1$
(Lemmas~\ref{lem:growth} and~\ref{lem:cone}); this is where interior slopes are needed.

\emph{The single infinite swap (Section~\ref{sec:swap}).} Suppose that with positive probability some
level carries infinite clusters of both signs. On an event that is not affected by finite changes we
choose a canonical representative of the difference for which this level is $0$; when every level
carries infinite clusters of both signs, the choice is supplied by the fold of \cite{P26}, carried out
at slope $u$ (Proposition~\ref{prop:fold}). We then exchange the two samples everywhere outside the
infinite minus clusters at level $0$. This is the six-vertex form of the infinite cluster swap of
\cite[Section~8.6.2]{Sheffield}. By Lemma~\ref{lem:FEmap} the image is a Gibbs measure, and it has at
least two infinite minus clusters at level $0$, an old minus cluster and an old plus cluster. But a
Gibbs measure of this kind has at most one, by a merging step followed by the argument of Burton and
Keane~\cite{BurtonKeane}, as in \cite[Lemma~8.5.6]{Sheffield} (Lemma~\ref{lem:unique}). This proves
Theorem~\ref{thm:levels}; Theorem~\ref{thm:dichotomy} follows in Section~\ref{sec:smooth}.

\emph{Offsets and the comparison of components (Sections~\ref{sec:offsets} and~\ref{sec:rationalstructure}).}
By Theorem~\ref{thm:dichotomy}(iii) the mean profiles of the extremal components of a smooth phase stay
within bounded distance of the plane of slope $u$, and translating a component by $v$ adds $u\cdot v$ to
its offset; so the spectrum is invariant and ergodic under the rotations by $u\cdot v$, hence Lebesgue
measure if $u$ has an irrational coordinate and uniform on a coset of $G_u$ otherwise. Ergodicity needs
the offset of the component as a measurable function of the gradient configuration, which we obtain
from the limit of the finite-volume specifications (Lemma~\ref{lem:lift}). Sheffield proves that slope and
spectrum determine the phase by passing to a limit of the product of two phases conditioned on nearly
equal offsets, and applying his Theorem~8.6.1 to that limit, which is not a product. We only have
Theorem~\ref{thm:levels} for products and their conditionings on events of positive probability, and
argue differently. At irrational slopes, Theorem~\ref{thm:dichotomy}(iii) orders almost every pair of
components of two phases $\mu_1,\mu_2$ according to their offsets; so for an increasing observable, its
means over the components of offset $t$ in $\mu_1$ and in $\mu_2$ are two nondecreasing functions of $t$
that interlace, and two such functions agree almost everywhere. At rational slopes the offsets of
two independent components agree with positive probability, and the ergodic theorem shows that
components with equal offsets are equal (Lemma~\ref{lem:equaloffsets}).

\emph{The planar coupling for $c\le\sqrt2$ (Section~\ref{sec:planar}).} By Theorem~\ref{thm:structure}, a
smooth phase of a rational slope has two different extremal components
$\nu_1\lel\nu_2\lel\nu_1+1$ that are invariant, up to integer shifts, under a full-rank lattice. For
independent samples of these, level $0$ has an infinite plus cluster and level $1$ an infinite minus
cluster. For a nearest-neighbour model these are disjoint connected subsets of the plane, monotone in
the configuration, and Sheffield's non-coexistence theorem \cite[Theorem~9.3.1]{Sheffield} forbids this.
Here the clusters are connected through bridges and can cross, but only at a block on which $D$ is a
checkerboard, $1$ on one diagonal and $0$ on the other, and the two bridges that cross belong to the
two different levels. Nothing forces the two levels to use the same residual energies. We couple them
antithetically, through one uniform variable per diagonal, so that for $q=c^{-2}\ge\frac12$ the two
bridges of a block are never both open (Figure~\ref{fig:planar}). The two clusters then become the
infinite cluster of a site configuration on a planar triangulation and the infinite cluster of its
complement; the configuration is monotone in $(\psi_2,-\psi_1)$ and in the uniform variables, and the
non-coexistence theorem in the form of Duminil-Copin, Raoufi and Tassion \cite[Theorem~1.5]{DRT}
applies. Remark~\ref{rem:obstruction} explains why this construction stops at $c=\sqrt2$.

\subsection{What is not covered, and organisation}

Section~\ref{sec:limits} lists what the paper does not prove: rational slopes other than
$(\frac12,\frac12)$ for $c>\sqrt2$; roughness and extremality at irrational slopes; uniqueness at
$(\frac12,\frac12)$ for $c>2$; and the cases $a\ne b$ and of a sublattice of translations.

Section~\ref{sec:setting} recalls the setting and the results of \cite{P26} that are used.
Section~\ref{sec:tilt} provides the tilt and the fold at an interior slope, and Section~\ref{sec:swap}
states and proves Theorem~\ref{thm:levels}. Section~\ref{sec:smooth}
proves Theorem~\ref{thm:dichotomy}, Section~\ref{sec:offsets} proves Theorem~\ref{thm:irrational},
Section~\ref{sec:rationalstructure} proves Theorem~\ref{thm:structure}, and Section~\ref{sec:planar} proves
Theorem~\ref{thm:rational} and Corollary~\ref{cor:all}. The appendices contain the free energy
bookkeeping, the proof of the fold at an interior slope, and two standard arguments.

\section{Setting, and the results of the zero-slope paper that are used}\label{sec:setting}

This section fixes the notation, which is that of \cite[Sections~2 and~3]{P26}, and recalls from
\cite{P26} the statements used below. Apart from the remarks on the group of translations, nothing in it
is new; Lemma~\ref{lem:equalmeans} is a standard fact, proved for completeness. Throughout the paper
$a=b=1$.

\subsection{Heights, the specification, slopes}\label{subsec:heights}

The faces of $\Z^2$ form the set $F=\Z^2$, a face being indexed by its lower left corner. For $x\in F$
the \emph{block} $B(x)=\{x,x+e_1,x+e_2,x+e_1+e_2\}$ is the set of four faces around one vertex of
$\Z^2$. Its two \emph{diagonals} are $d^+_x=\{x,x+e_1+e_2\}$ and $d^-_x=\{x+e_1,x+e_2\}$; $\Diag$ is the
set of all diagonals, and $d^\perp$ denotes the other diagonal of the block of $d$. Faces are
\emph{NN-adjacent} if $|x-y|_1=1$, and \emph{$*$-adjacent} if they are NN-adjacent or form a diagonal.

Let $\Omega$ be the set of $\psi:F\to\Z$ with $\psi(x+e_i)-\psi(x)\in\{0,1\}$ for all $x$ and $i=1,2$,
the \emph{admissible} functions. With the parity convention $h(x)\equiv x_1+x_2\pmod2$, height functions
of arrow configurations correspond to elements of $\Omega$ through $h=2\psi-x_1-x_2$, and arrow
configurations to gradients $\nabla\psi$ of elements of $\Omega$. For $\psi\in\Omega$ and a diagonal $d$
let $\sa(\psi;d)\in\{0,1\}$ be $1$ exactly when $h$ takes the same value on the two faces of $d$. The
weight of the vertex surrounded by $B(x)$ is $w_x(\psi)=c^{\,\sa(\psi;d^+_x)+\sa(\psi;d^-_x)-1}$
\cite[Lemma~2.1]{P26}.

For a finite set $\Lambda\subset F$ and $\psi\in\Omega$, $\gamma_\Lambda(\cdot\mid\psi)$ is the probability
measure on the elements of $\Omega$ that agree with $\psi$ off $\Lambda$, with weights proportional to
$\prod_{x:\,B(x)\cap\Lambda\ne\emptyset}w_x$. These kernels form the \emph{six-vertex specification}; they
commute with adding a constant to $\psi$ and with translations. A \emph{Gibbs measure on heights} is a
probability measure $\nu$ on $\Omega$ with $\nu\gamma_\Lambda=\nu$ for every finite $\Lambda$. A
\emph{gradient Gibbs measure} is a probability measure $\mu$ on gradient configurations with
$\mu\gamma_\Lambda=\mu$ for every finite $\Lambda$, where $\gamma_\Lambda$ acts on $\psi$ modulo constants. It
is \emph{smooth} if it is the gradient law of a Gibbs measure on heights and \emph{rough} otherwise. We
write $\grad(\nu)$ for the gradient law of a measure $\nu$ on $\Omega$.

The translations act by $(\theta_v\psi)(x)=\psi(x+v)$, $v\in\Z^2$, and on measures by image. For a
translation-invariant gradient measure $\mu$,
\[
S(\mu):=\bigl(\mu(\psi(e_1)-\psi(0)),\ \mu(\psi(e_2)-\psi(0))\bigr)\in[0,1]^2
\]
is its \emph{slope}; then $\mu(\psi(x)-\psi(0))=S(\mu)\cdot x$ for every $x$. A \emph{phase} is a gradient
Gibbs measure that is invariant and ergodic under the translations of $\Z^2$. For a slope
$u\in(0,1)^2$ we write $s:=2u-(1,1)\in(-1,1)^2$ for the corresponding slope of $h$.

We use the standard facts on extremal Gibbs measures in the form of
\cite[Lemmas~3.2.1--3.2.4]{Sheffield}, which Sheffield takes from Georgii's book~\cite{Georgii}; they hold
for Gibbs measures on heights and, as stated there, for gradient Gibbs measures. A Gibbs measure is
extremal if and only if it is trivial on the tail $\sigma$-field, and two distinct extremal Gibbs
measures are mutually singular on the tail $\sigma$-field \cite[Lemma~3.2.1(2)]{Sheffield}. If $\nu$ is
extremal, then for $\nu$-almost every $\psi$, $\gamma_{\Lambda_N}(A\mid\psi)\to\nu(A)$ for every event $A$ that
depends on finitely many heights, along any increasing sequence of square boxes whose union is $F$
(we use $\Lambda_N=[-N,N]^2$ and its translates) \cite[Lemma~3.2.3(1)]{Sheffield}. Every Gibbs measure $\nu'$ has a unique
\emph{extremal decomposition} $\nu'=\int\nu\,w(\dd\nu)$, with $w$ a probability measure on the extremal
Gibbs measures \cite[Lemma~3.2.4]{Sheffield}.

\subsection{The group of translations}\label{subsec:lattices}

The specification is invariant under the full group $L=\Z^2$ in the coordinates $\psi$. It is not in the
coordinates $h$, which carry the parity convention; there the natural group is the parity-preserving
sublattice $L_{\mathrm{ev}}=\{v:\ v_1+v_2\text{ even}\}$. Sheffield's \emph{dual lattice} of a group $L$ of
translations is $\tilde L=\{u:\ u\cdot v\in\Z\text{ for all }v\in L\}$. For $L=\Z^2$ it is $\Z^2$, which does not
meet $(0,1)^2$. For $L_{\mathrm{ev}}$ it is $\Z^2\cup(\Z^2+(\frac12,\frac12))$, which meets $(0,1)^2$ only in
$(\frac12,\frac12)$. So for either choice the slope $(\frac12,\frac12)$ is the only interior slope that can
lie in a dual lattice, and for $L=\Z^2$ every rational interior slope $u$ has a group
$G_u=\{u\cdot v\bmod1:\ v\in\Z^2\}$ of order $n\ge2$.

All statements of this paper are for $L=\Z^2$. The arguments use translation invariance only under a
lattice of full rank, but they do not transfer to $L_{\mathrm{ev}}$ word for word: for example, the proof of
Lemma~\ref{lem:growth} uses the shifts by $e_j\notin L_{\mathrm{ev}}$, and one step of the proof of
\cite[Proposition~3.11]{P26} must then be run at one face of each class of $\Z^2/L_{\mathrm{ev}}$. We have
not written out that case and claim nothing for it.

\subsection{Increasing functions}\label{subsec:increasing}

For probability measures $\nu,\nu'$ on $\Omega$, $\nu\lel\nu'$ means $\nu(f)\le\nu'(f)$ for every bounded
increasing function $f$ of the heights on finitely many faces. If $\psi(x)$ is integrable under both
for every $x$, then $\nu(f)\le\nu'(f)$ also holds for every increasing function $f$ of the heights on a
finite set $W$ with $|f|\le C(1+\sum_{x\in W}|\psi(x)|)$, by truncation and dominated convergence; in
particular $m_\nu(x):=\nu(\psi(x))\le m_{\nu'}(x)$.

\begin{lemma}[Equal means]\label{lem:equalmeans}
Let $\nu\lel\nu'$, with $\psi(x)$ integrable under both for every $x$, and $m_\nu=m_{\nu'}$. Then
$\nu=\nu'$. Moreover, $\nu\lel\nu'\lel\nu$ implies $\nu=\nu'$ without any integrability.
\end{lemma}

\begin{proof}
Let $f$ be increasing with values in $[0,1]$, depending on the heights in a finite set $W$, and put
$g:=\sum_{x\in W}\psi(x)-f$. Raising one height in $W$ by one unit raises $\sum_W\psi$ by $1$ and $f$ by at
most $1$, so $g$ is increasing, and $|g|\le1+\sum_W|\psi|$. Hence $\nu(g)\le\nu'(g)$, that is
$\nu'(f)\le\nu(f)$, and so $\nu(f)=\nu'(f)$. The indicators of the events $\{\psi(x_j)\ge k_j,\ j\le m\}$ are
increasing, and these events form a $\pi$-system that generates the product $\sigma$-field. For the last
claim, $\nu(f)=\nu'(f)$ for all bounded increasing local $f$ by assumption.
\end{proof}

\subsection{Pressure, and the existence of phases}\label{subsec:pressure}

Let $\XX$ be the subshift of finite type of the gradients of elements of $\Omega$
\cite[Section~2.3]{P26}. For a translation-invariant probability measure $\mu$ on $\XX$ put
\[
P(\mu):=\sfh(\mu)+\mu(\log w_0),
\]
with $\sfh(\mu)$ the Kolmogorov--Sinai entropy of the $\Z^2$-action and $w_0$ the weight of the vertex
surrounded by $B(0)$. Sheffield's \emph{specific free energy} $\SFE$ and \emph{surface tension}
$\sigma(u)$, the infimum of $\SFE$ over the translation-invariant gradient measures of slope $u$, are
defined in \cite[Section~2.3 and Chapter~4]{Sheffield}. The six-vertex specification is, in the variable
$\psi$, the gradient specification of a perturbed Lipschitz simply attractive potential in his sense
\cite[Proposition~2.2]{P26}, the interior $U_\Phi$ of the set of slopes of finite surface tension is
$(0,1)^2$, and
$\SFE(\mu)=-P(\mu)+\mathrm{const}$ for translation-invariant measures carried by admissible
configurations, with a constant that does not depend on $\mu$ \cite[Lemma~2.4(i)]{P26}.

The uniqueness theorems of this paper say ``exactly one''. The existence half is not new; we assemble
it from results of Sheffield and of Lammers and Tassy, as in the proof of \cite[Corollary~1.3]{P26},
and do not reprove them.

\begin{lemma}[Existence]\label{lem:existence}
Let $c\ge1$ and $u\in(0,1)^2$. Then there is a phase of slope $u$.
\end{lemma}

\begin{proof}
The level sets of $\SFE$ are closed and sequentially compact in the topology of local convergence
\cite[Theorem~2.4.2]{Sheffield}, and the slope is the mean of a bounded local function, so some
translation-invariant measure $\mu$ of slope $u$ has $\SFE(\mu)=\sigma(u)$. The specific free energy
respects the ergodic decomposition \cite[Theorem~3.3.2]{Sheffield}, and $\sigma$ is convex, so
$\sigma(u)=\int\SFE(\mu')\ge\int\sigma(S(\mu'))\ge\sigma(u)$, the integrals being over the ergodic components
$\mu'$ of $\mu$. Hence almost every component has $\SFE(\mu')=\sigma(S(\mu'))$, and there is equality in
Jensen's inequality, so $\sigma$ coincides with an affine function on the convex hull of a set of full
measure for the law of $S(\mu')$. If this law were not a point mass, the hull would contain a nondegenerate segment
through its barycentre $u$, part of which lies in $(0,1)^2$; this contradicts the strict convexity of
$\sigma$ on $(0,1)^2$ for $c\ge1$ \cite[Theorem~13.16]{LammersTassy} (see the proof of
\cite[Corollary~1.3]{P26} for the translation of their hypothesis and coordinates). So almost every
component has slope $u$ and minimises $\SFE$ among the measures of slope $u$; such a measure is a
gradient Gibbs measure \cite[Theorem~2.5.2]{Sheffield}.
\end{proof}

\subsection{Triples, clusters and swaps}\label{subsec:swaps}

From now on $c>1$ and $q:=c^{-2}\in(0,1)$. The following objects are those of
\cite[Sections~2.4 and~3]{P26}, which extends Sheffield's cluster swapping
\cite[Sections~8.1--8.5]{Sheffield} to the diagonal interaction of the six-vertex model.

\emph{Triples.} A \emph{triple} is $\om=(\psi_1,\psi_2,n)$ with $\psi_1,\psi_2\in\Omega$ and
$n:\Diag\to\Z_{\ge0}$, taken modulo the common shifts $(\psi_1,\psi_2)\mapsto(\psi_1+t,\psi_2+t)$, so that the
difference $D:=\psi_2-\psi_1$ is an \emph{honest} integer-valued function. The number $n_d$ is the
\emph{residual energy} of the diagonal $d$. Let $\Om$ be the space of triples. A \emph{lift} of a
gradient triple $(\nabla\psi_1,\nabla\psi_2,n)$ is a triple with these gradients; the lifts of a gradient
triple differ by the \emph{vertical shifts} $V_t:(\psi_1,\psi_2,n)\mapsto(\psi_1,\psi_2+t,n)$, $t\in\Z$. Put
\[
\tau_d(\om):=n_d-\tfrac12\bigl(\sa(\psi_1;d)+\sa(\psi_2;d)\bigr),
\]
and let $\pi$ be the product over $\Diag$ of the geometric law $\pi_0(j)=(1-q)q^j$, $j\ge0$. For finite
$\Lambda\subset F$ let $E(\Lambda)$ be the set of diagonals with a face in $\Lambda$, and let
$\gb_\Lambda(\cdot\mid\om)$ be the kernel that resamples $\psi_1$ and $\psi_2$ on $\Lambda$ from
$\gamma_\Lambda(\cdot\mid\psi_1)\otimes\gamma_\Lambda(\cdot\mid\psi_2)$ and $n$ on $E(\Lambda)$ from $\pi$. Its
density on the countable set of triples that agree with $\om$ off $(\Lambda,E(\Lambda))$ is proportional to
$\prod_{d\in E(\Lambda)}q^{\tau_d}$ \cite[(2.1)]{P26}. If $\mu_1,\mu_2$ are gradient Gibbs measures, the law
\[
\mub:=\mu_1\otimes\mu_2\otimes\pi
\]
of the gradient triple is invariant under every $\gb_\Lambda$.

\emph{Clusters.} Let $\ell\in\Z$. A diagonal $d=\{x,y\}$ with $D=\ell$ on $d^\perp$ is an
\emph{$\ell$-saddle} of sign $+$ if $D(x)=D(y)=\ell+1$ and of sign $-$ if $D(x)=D(y)=\ell-1$, and
\emph{$\ell$-monotone} if
$\{D(x),D(y)\}=\{\ell+1,\ell-1\}$. The graph $G_\ell(\om)$ has as vertices the faces with $D\ne\ell$, an edge
between any two NN-adjacent vertices, which then have the same sign of $D-\ell$, and an edge, an
\emph{open bridge}, for every $\ell$-saddle $d$ with $n_d=0$. Its components are the \emph{FK clusters at
level $\ell$}, \emph{plus} or \emph{minus} according to the sign of $D-\ell$.

\emph{Swaps.} For $A\subset F$ let $s^\ell_A(\psi_1,\psi_2)$ be the pair equal to
$(\psi_2-\ell,\psi_1+\ell)$ on $A$ and to $(\psi_1,\psi_2)$ off $A$. For a union $A$ of FK clusters at level
$\ell$ of $\om$ let
\[
\Sigma^\ell_A(\om):=(s^\ell_A(\psi_1,\psi_2),n'),\qquad n'_d:=n_d+\chi_d/2,
\]
where $\chi_d$ is the change of $\sa(\psi_1;d)+\sa(\psi_2;d)$ under $s^\ell_A$.

\emph{Levels with infinite clusters.} For $\om\in\Om$ let $I^+(\om)$, respectively $I^-(\om)$, be the set
of levels $\ell$ at which $G_\ell(\om)$ has an infinite plus, respectively minus, cluster. Under $V_t$
these sets are shifted by $t$. Put
\[
\begin{aligned}
E_\emptyset&:=\{I^+=\emptyset=I^-\}, & \Etop&:=\{I^+\ne\emptyset,\ \sup I^+<\infty\}, &
\Ebot&:=\{I^-\ne\emptyset,\ \inf I^->-\infty\},\\
E_+&:=\{I^+=\Z,\ I^-=\emptyset\}, & E_-&:=\{I^+=\emptyset,\ I^-=\Z\}, & \EZZ&:=\{I^+=\Z=I^-\}.
\end{aligned}
\]
An event of triples is \emph{robust} if it is invariant under every $V_t$, under translations, and under
every change of the triple on finitely many faces and diagonals. A robust event is an event of the
gradient triple. Let $\Ex$ be the exchange of the two copies.

We use the following statements of \cite{P26}. They are proved there for every $c>1$, and no
hypothesis on the slope is made.
\begin{itemize}
\item[(S1)] \emph{Lattice property} \cite[Lemma~3.1]{P26}. If $\psi,\psi'\in\Omega$, then
$\psi\vee\psi'$ and $\psi\wedge\psi'$ are in $\Omega$.
\item[(S2)] \emph{Differences} \cite[Lemma~3.2]{P26}. $|D(x)-D(y)|\le1$ for NN-adjacent faces and
$\le2$ for the two faces of a diagonal. At an $\ell$-saddle $d$, $\sa(\psi_1;d)=\sa(\psi_2;d)=1$; at an
$\ell$-monotone diagonal both vanish.
\item[(S3)] \emph{Swaps} \cite[Lemmas~3.3 and~3.4]{P26}. Let $A$ be a union of FK clusters at level
$\ell$ of $\om$, finite or not. Then $\Sigma^\ell_A(\om)$ is a triple, $\tau_d$ is unchanged for every $d$,
and $G_\ell(\Sigma^\ell_A\om)=G_\ell(\om)$ as graphs, with the sign reversed exactly on $A$. The number
$\chi_d$ is determined by the pattern of $D$ on the block of $d$ and by $A\cap d$; it is $-2$ if $d$ is an
$\ell$-saddle with exactly one face in $A$, $+2$ if $d$ is $\ell$-monotone with exactly one face in $A$,
and $0$ otherwise. The sum $\psi_1+\psi_2$ is preserved, by the definition of $s^\ell_A$.
\item[(S4)] \emph{Finite swaps preserve the kernel} \cite[Lemma~3.5]{P26}. Let $\Lambda$ be finite and
let $\om\mapsto A(\om)$ select a union of FK clusters at level $\ell$ contained in $\Lambda$, depending only
on $G_\ell(\om)$ and on the restriction of $\om$ to the complement of $(\Lambda,E(\Lambda))$. Then
$\Theta(\om):=\Sigma^\ell_{A(\om)}(\om)$ is an involution that changes $\om$ only on $(\Lambda,E(\Lambda))$, and
$\gb_\Lambda(\Theta^{-1}(\cdot)\mid\om)=\gb_\Lambda(\cdot\mid\om)$ for every $\om$. We use the rules ``the FK
cluster at level $\ell$ of a given face, if it is contained in $\Lambda$'' and ``all FK clusters at level
$\ell$ contained in $\Lambda$''.
\item[(S5)] \emph{Monotonicity in the level} \cite[Lemma~3.6]{P26}. $I^+$ is a down-set and $I^-$ an
up-set of $\Z$.
\item[(S6)] \emph{Robustness} \cite[Lemma~3.10]{P26}. Two triples that agree off finitely many faces and
diagonals have the same $I^+$ and $I^-$. In particular the six events above are robust.
\item[(S7)] \emph{One-sided cases} \cite[Proposition~3.11]{P26}. If $\mu_1,\mu_2$ are
translation-invariant gradient Gibbs measures, then $\mub(E_+)=\mub(E_-)=0$.
\item[(S8)] \emph{Exchangeability} \cite[Lemma~3.9]{P26}. Let $\mu_1,\mu_2$ be gradient Gibbs measures
and $E$ a robust event on which, $\mub$-almost surely, all FK clusters at level $0$ of every lift are
finite. Then $\mub(g\circ\Ex;E)=\mub(g;E)$ for every bounded local function $g$ of the gradient pair. If
moreover $\mu_1,\mu_2$ are phases and $\mub(E)>0$, then $\mu_1=\mu_2$.
\item[(S9)] \emph{A canonical lift makes a marginal smooth} \cite[Lemma~3.12]{P26}. Let $\mu_2$ be an
ergodic gradient Gibbs measure and $\mu_1$ a translation-invariant gradient measure. Let $\Ebar$ be an
event of the gradient triple with $\mub(\Ebar)>0$ and $\fd$ a measurable map that assigns to each gradient
triple in $\Ebar$ a function $\fd:F\to\Z$ with $\nabla\fd=\nabla\psi_2-\nabla\psi_1$, such that
\textup{(a)} $\Ebar$ is invariant under translations, and \textup{(b)} if the gradient triple is in
$\Ebar$ and $\tilde\psi_2\in\Omega$ differs from $\psi_2$ on finitely many faces, then
$(\nabla\psi_1,\nabla\tilde\psi_2,n)\in\Ebar$ and $\fd$ changes by $\tilde\psi_2-\psi_2$. Then $\mu_2$ is
smooth. The same holds with the roles of the two copies exchanged, $\fd$ then changing by
$-(\tilde\psi_1-\psi_1)$.
\item[(S10)] \emph{A top or a bottom level} \cite[Proposition~3.13]{P26}. If $\mu_1,\mu_2$ are phases
and $\mub(\Etop\cup\Ebot)>0$, then $\mu_1$ and $\mu_2$ are both smooth. The lift used is $\fd:=D-\max I^+$ on
$\Etop$ and $\fd:=D-\min I^-$ on $\Ebot$.
\end{itemize}

Two comments. In \cite{P26}, (S7) and (S8) are stated under the standing assumption that
$\mu_1,\mu_2$ are translation-invariant. The first claim of (S8) does not need it: its proof uses the $\sigma$-finite
measure $\MM:=\sum_{j\in\Z}\law(\text{the lift with }D(0)=j)$, the fact that $\MM$ restricted to
$\{D(0)=j\}$ is a copy of $\mub$, the invariance $\MM\gb_\Lambda=\MM$, which is proved in
\cite[Lemma~3.7(ii)]{P26} with a reference face outside $\Lambda$, and (S4); none of these uses
translations. We use this in the proof of Theorem~\ref{thm:dichotomy}(ii). Secondly, (S3) is stated in
\cite{P26} for an arbitrary union of FK clusters, and its proof is local, so infinite unions are
allowed; we use this in Section~\ref{sec:swap}.

\section{The tilt, and the fold at an interior slope}\label{sec:tilt}

Throughout Sections~\ref{sec:tilt}--\ref{sec:planar}, $c>1$. This section provides the two tools that
depend on the slope. The first is the statement that a map of pairs which preserves the weight, and
which can be undone on a box from little boundary information, sends a conditioned product of two
phases of slope $u$ to a Gibbs measure (Lemma~\ref{lem:FEmap}). In \cite[Section~4]{P26} this was proved
for the fold at the slope $(\frac12,\frac12)$, where a phase maximises the pressure among all
translation-invariant measures because of the symmetry $h\mapsto-h$ \cite[Lemma~2.4]{P26}. Here the
symmetry is replaced by a tilt, and the statement is made for a general map, because it is used twice:
for the fold, and for the infinite swap of Section~\ref{sec:swap}. The second tool is the growth of the
heights along the axes (Lemmas~\ref{lem:growth} and~\ref{lem:cone}). With these, the fold of \cite{P26} works
at every interior slope (Proposition~\ref{prop:fold}).

\subsection{The tilt}\label{subsec:tilt}

For $u'\in[0,1]^2$ let
\[
p(u'):=\sup\bigl\{P(\mu):\ \mu\text{ a translation-invariant probability measure on }\XX\text{ with }S(\mu)=u'\bigr\}.
\]
The set is nonempty: take $\psi(x)=g_1(x_1)+g_2(x_2)$ with $g_i$ having independent Bernoulli$(u'_i)$
increments. Since $0\le\sfh\le\log4$ and $|\log w_0|\le\log c$, $p$ is finite, and it is concave because $P$
and $S$ are affine.

\begin{lemma}[Tilted equilibrium]\label{lem:tilt}
Let $u\in(0,1)^2$. There is $\lambda\in\R^2$ with $p(u')\le p(u)+\lambda\cdot(u'-u)$ for all $u'\in[0,1]^2$. Put
\[
P_\lambda(\mu):=P(\mu)-\lambda\cdot S(\mu),\qquad P^*_\lambda:=p(u)-\lambda\cdot u .
\]
Then $P_\lambda(\mu)\le P^*_\lambda$ for every translation-invariant probability measure $\mu$ on $\XX$, and
$P_\lambda(\mu)=P^*_\lambda$ for every phase $\mu$ of slope $u$.
\end{lemma}

\begin{proof}
A finite concave function on a convex set has a supergradient at every interior point. For
translation-invariant $\mu$, $P(\mu)\le p(S(\mu))$ by definition, so
$P_\lambda(\mu)\le p(S(\mu))-\lambda\cdot S(\mu)\le p(u)-\lambda\cdot u$. Let $\mu$ be a phase of slope $u$. The
six-vertex specification is that of a perturbed Lipschitz simply attractive potential with integer
heights \cite[Proposition~2.2]{P26}, and $u\in U_\Phi=(0,1)^2$, so the variational principle
\cite[Theorem~6.3.1]{Sheffield} gives $\SFE(\mu)=\sigma(u)$, the infimum of $\SFE$ over the
translation-invariant gradient measures of slope $u$. By \cite[Lemma~2.4(i)]{P26},
$\SFE=-P+\mathrm{const}$ on the translation-invariant measures carried by admissible configurations, and
$\SFE=+\infty$ for the others, since the nearest-neighbour part of the potential is infinite off
$\Omega$. Hence $P(\mu)=p(u)$.
\end{proof}

We fix $u\in(0,1)^2$ and such a $\lambda$ for the rest of the section. The symmetry $h\mapsto-h$, which
\cite{P26} uses to see that the slope $(\frac12,\frac12)$ minimises $\sigma$, is not used.

\subsection{Free energy with a tilt}\label{subsec:FE}

For a box $\Lambda$, ``gradients on $\Lambda$'' are the increments between pairs of faces that both lie in
$\Lambda$, and a \emph{pattern} on $\Lambda$ consists of the gradients on $\Lambda$ of a pair
$(\psi_1,\psi_2)$, of the residual energies $n_d$ of the diagonals $d\subset\Lambda$, and possibly of
\emph{decorations}, further variables with finitely many values. For such a pattern put
\[
W_\Lambda:=\prod_{d\subset\Lambda}q^{\tau_d},\qquad
J^j_\Lambda:=\sum_{x,\,x+e_j\in\Lambda}\ \sum_{i=1,2}\bigl(\psi_i(x+e_j)-\psi_i(x)\bigr),\qquad
W^\lambda_\Lambda:=W_\Lambda\cdot e^{-\lambda\cdot J_\Lambda},
\]
with $J_\Lambda=(J^1_\Lambda,J^2_\Lambda)$; these are functions of the gradients and of the residual energies
only. For a random pattern $Z_\Lambda$ with law $\eta$ put
\[
\FE^\lambda(Z_\Lambda):=\sum_z\eta(z)\log\frac{\eta(z)}{W^\lambda_\Lambda(z)} .
\]
For a translation-invariant law $Q$ of a pair process, that is, of a gradient pair possibly with
decorations, with gradient marginals $Q^1,Q^2$, put
\[
P^{(2)}_\lambda(Q):=\sfh(Q)+\log c\cdot Q\Bigl(\sum_{d\in\{d^+_0,d^-_0\}}\bigl[\sa(\psi_1;d)+\sa(\psi_2;d)\bigr]\Bigr)
-\lambda\cdot\bigl(S(Q^1)+S(Q^2)\bigr),
\]
and let
\[
F^*:=-(2P^*_\lambda+2\log c)+2\log(1-q).
\]
Without the tilt these are the quantities of \cite[Section~4.5]{P26}. The number $F^*$ is the free
energy per face of two independent phases of slope $u$ with independent residual energies, and no
translation-invariant triple has less:

\begin{lemma}[Free energy bookkeeping]\label{lem:FEbook}\leavevmode
\begin{enumerate}
\item[(a)] For every translation-invariant law $Q$ of a pair process on admissible pairs whose
decorations take, on a box $\Lambda$, at most $e^{o(|\Lambda|)}$ values given the gradient pair on $\Lambda$:
$P^{(2)}_\lambda(Q)\le2P^*_\lambda+2\log c$.
\item[(b)] For every translation-invariant law $\tilde Q$ of a gradient triple
$(\nabla\psi_1,\nabla\psi_2,n)$ with $n$ taking values in $\Z_{\ge0}^{\Diag}$:
$\liminf_\Lambda|\Lambda|^{-1}\FE^\lambda(\text{triple pattern on }\Lambda\text{ under }\tilde Q)\ge F^*$.
\item[(c)] For $\mub=\mu_1\otimes\mu_2\otimes\pi$ with $\mu_1,\mu_2$ phases of slope $u$, the limit in
\textup{(b)} exists and equals $F^*$.
\item[(d)] Let $\Ebar$ be a translation-invariant event of gradient triples with $\mub(\Ebar)>0$, and
$\kappa:=\mub(\cdot\mid\Ebar)$. Then
$\limsup_\Lambda|\Lambda|^{-1}\FE^\lambda(\text{triple pattern on }\Lambda\text{ under }\kappa)\le F^*$.
\end{enumerate}
\end{lemma}

Here limits are along boxes $\Lambda\uparrow F$, and the triple pattern on $\Lambda$ is the pattern without
decorations. Part~(d) is what allows a source that is not a product: conditioning a product of phases
on a translation-invariant event does not raise the free energy, because the free energy per face is
affine under mixtures and its other part cannot go below $F^*$.

\begin{lemma}[Free-energy-preserving maps give Gibbs measures]\label{lem:FEmap}
Let $\mu_1,\mu_2$ be phases of slope $u\in(0,1)^2$, $\mub$ their gradient triple law, $\Ebar$ a
translation-invariant event with $\mub(\Ebar)>0$, and $\kappa=\mub(\cdot\mid\Ebar)$. Let $\Psh$ be a
translation-invariant probability measure on a standard Borel space $\cS$ with a measurable action of
$\Z^2$, with an equivariant measurable map to gradient triples whose image law is $\kappa$, and let
$R:\cS\to\Om$ be an equivariant measurable map and $\rhob:=\Psh\circ R^{-1}$. Suppose that for every box
$\Lambda$ there are functions $X_\Lambda,Y_\Lambda,B_\Lambda$ on $\cS$ such that
\begin{enumerate}
\item[\textup{(G1)}] $X_\Lambda$ consists of the gradient triple pattern on $\Lambda$ and of decorations that
take at most $e^{o(|\Lambda|)}$ values given that pattern;
\item[\textup{(G2)}] $Y_\Lambda$ consists of the gradients on $\Lambda$ of the pair of $R(\cdot)$, of its
residual energies $n'_d$ for $d\subset\Lambda$, and of the restriction to $\Lambda$ of a
translation-covariant decoration field of the pair of $R(\cdot)$ that takes at most $e^{o(|\Lambda|)}$
values on $\Lambda$ given the gradient pair on $\Lambda$, and from which, together with the gradients, the
honest difference $D'$ of $R(\cdot)$ can be recovered almost surely;
\item[\textup{(G3)}] $B_\Lambda$ takes at most $e^{o(|\Lambda|)}$ values; $(X_\Lambda,B_\Lambda)$ and
$(Y_\Lambda,B_\Lambda)$ determine each other; and $W_\Lambda$ and the gradients of $\psi_1+\psi_2$ on $\Lambda$
are the same for $X_\Lambda$ and for $Y_\Lambda$.
\end{enumerate}
Then $\rhob$ is a translation-invariant probability measure on $\Om$ with $\rhob\gb_\Lambda=\rhob$ for every
finite $\Lambda$: under $\rhob$ the residual energies are independent with law $\pi_0$ and independent of
the pair, and the pair satisfies the DLR equations for $\gamma_\Lambda\otimes\gamma_\Lambda$ with honest
difference.
\end{lemma}

Both lemmas are proved in Appendix~\ref{app:FE}. The proof of Lemma~\ref{lem:FEmap} follows
\cite[Lemmas~4.5, 4.8, 4.9 and Proposition~4.7]{P26}: by (G3) the map costs at most the entropy of
$B_\Lambda$, so by Lemma~\ref{lem:FEbook} the image attains the bound $F^*$; this forces its residual
energies to be independent and geometric and its pair marginal to maximise the tilted pressure of
pairs; and the Lanford--Ruelle theorem for subshifts of finite type \cite[Theorem~1.1(b)]{BGMT}, applied
to the pair reduced modulo $N$ with an interaction that contains the tilt, makes the pair a Gibbs
measure. The tilt is compatible with each step for two reasons: $J_\Lambda$ depends only on the gradients
of $\psi_1+\psi_2$, which (G3) keeps fixed; and when a box is resampled with its exterior fixed, the tilt
telescopes along each line to a quantity fixed by the exterior, so it does not change the conditional
law.

\subsection{Linear growth and the cone}\label{subsec:growth}

\begin{lemma}[Linear growth]\label{lem:growth}
Let $\mu$ be a phase of slope $u$ and $s=2u-(1,1)$. Then $\mu$-almost surely
$(h(me_j)-h(0))/m\to s_j$ and $(h(-me_j)-h(0))/m\to-s_j$ as $m\to\infty$, for $j=1,2$. If $D$ is the honest
difference of a triple whose law is a translation-invariant probability measure on $\Om$, then
$D(\pm me_j)/m\to0$ almost surely.
\end{lemma}

\begin{proof}
As in \cite[Lemma~4.11]{P26}. By Birkhoff's theorem for the shift by $e_j$, $(h(me_j)-h(0))/m$ converges
almost surely. The limit is invariant under the other translation, because
$|h(me_j+e_i)-h(me_j)|\le1$; hence it is constant by ergodicity, and equal to the mean increment $s_j$.
For $D$, whose NN increments are bounded by $1$, the limit exists by Birkhoff's theorem and is $0$
because $D(me_j)$ has the law of $D(0)$.
\end{proof}

\begin{lemma}[Cone]\label{lem:cone}
Let $h:F\to\Z$ satisfy $|h(x)-h(y)|\le|x-y|_1$ for all $x,y$, and
\[
\liminf_{m\to\infty}\frac{h(\pm me_j)-h(0)}m>-1\qquad\text{for }j=1,2\text{ and both signs.}
\]
Then $\{x:\ h(x)+|x|_1<A\}$ is finite for every $A$.
\end{lemma}

\begin{proof}
If $h(x)-h(0)\le-|x|_1+t$, then $h(x_1,0)-h(0)\le h(x)-h(0)+|x_2|\le-|x_1|+t$, which bounds $|x_1|$ by the
hypothesis along $e_1$; likewise $|x_2|$.
\end{proof}

For phases of an interior slope $|s_j|<1$, so Lemmas~\ref{lem:growth} and~\ref{lem:cone} apply to the
heights $h_1,h_2$ of two samples, and to every $h$ with $|h-h_i|\le2|D'|+\mathrm{const}$ for a difference $D'$
as in Lemma~\ref{lem:growth}.

\subsection{The fold at slope \texorpdfstring{$u$}{u}}\label{subsec:fold}

We recall the fold of \cite[Section~4]{P26}, which is Sheffield's repeated swap
\cite[Section~8.6.3]{Sheffield} for diagonal interactions. Fix the band width $M:=2$. For a triple
$\om$ with $I^-(\om)=\Z$ and $j\in\Z$ let $T_j(\om)$ be the union of the infinite minus FK clusters at
level $jM$. The \emph{band index} $k(x):=\min\{j:\ x\in T_{j+1}\}$ is a well-defined integer, and
$k(V_{2M}\om)=k(\om)+2$ \cite[Lemma~4.1]{P26}. With
\[
g_k(p_1,p_2):=\begin{cases}(p_1+kM/2,\ p_2-kM/2)&k\text{ even},\\ (p_2-(k+1)M/2,\ p_1+(k+1)M/2)&k\text{ odd,}\end{cases}
\]
the \emph{fold} is $R(\om):=(\psi_1',\psi_2',n')$, where
\[
(\psi_1',\psi_2')(x):=g_{k(x)}(\psi_1(x),\psi_2(x)),\qquad
n'_d:=n_d+\tfrac12\bigl([\sa(\psi_1';d)+\sa(\psi_2';d)]-[\sa(\psi_1;d)+\sa(\psi_2;d)]\bigr).
\]
It is a triple, with $\tau_d(R\om)=\tau_d(\om)$ for every $d$ and $\psi_1'+\psi_2'=\psi_1+\psi_2$; it
commutes with translations and satisfies $R(V_{2M}\om)=R(\om)$, so it is defined on
$\Om/\langle V_{2M}\rangle$ \cite[Lemma~4.2]{P26}. The \emph{double bands} are
$\Pi_m:=\{x:k(x)\in\{2m,2m+1\}\}$ and $\Pi'_m:=\{x:k(x)\in\{2m-1,2m\}\}$. Every plus FK cluster at level $0$
of $R(\om)$ is contained in one $\Pi_m$, and every minus FK cluster at level $M$ of $R(\om)$ in one
$\Pi'_m$ \cite[Lemma~4.3(b)]{P26}. For a gradient triple in $\EZZ$ and a lift $D$ of it, let
$\cM(\om;D)$ be the set of $m$ such that $\Pi_m$ contains an infinite plus FK cluster at level $0$ of the
image of that lift, and $\cM'(\om;D)$ the set of $m$ such that $\Pi'_m$ contains an infinite minus FK
cluster at level $M$ of it. The lifts of a gradient triple fall into $2M$ classes modulo $V_{2M}$, and
within a class $V_{2M}$ shifts $\cM$ and $\cM'$ by one.

The statements of \cite{P26} just quoted concern single triples with $I^-=\Z$. The slope entered the
rest of \cite[Section~4]{P26} only through the free energy and the growth of the heights.

\begin{proposition}[The fold at an interior slope]\label{prop:fold}
Let $\mu_1,\mu_2$ be phases of slope $u\in(0,1)^2$, not necessarily distinct, and suppose that
$\mub(\EZZ)>0$. Then there are a translation-invariant event $\Ebar_0\subset\EZZ$ of gradient triples with
$\mub(\Ebar_0)>0$, invariant under finite modifications of the triple, and a measurable map $\fd$ that
assigns to each gradient triple of $\Ebar_0$ an honest lift $\fd:F\to\Z$ of $\nabla\psi_2-\nabla\psi_1$, such
that $\fd$ commutes with translations and, if $(\psi_1,\psi_2,n)$ is replaced by a triple
$(\tilde\psi_1,\tilde\psi_2,\tilde n)$ with $\tilde\psi_i-\psi_i$ and $\tilde n-n$ finitely supported, then
the new gradient triple is in $\Ebar_0$ and
\[
\fd(\nabla\tilde\psi_1,\nabla\tilde\psi_2,\tilde n)=\fd(\nabla\psi_1,\nabla\psi_2,n)+(\tilde\psi_2-\psi_2)-(\tilde\psi_1-\psi_1).
\]
In particular $\fd$ is unchanged by finite modifications of $n$, and changes by $\tilde\psi_2-\psi_2$
(by $-(\tilde\psi_1-\psi_1)$) under a finite modification of $\psi_2$ (of $\psi_1$).
\end{proposition}

The event and the lift are those of the proof of \cite[Theorem~1.4]{P26}: $\Ebar_0$ is the event, inside
$\EZZ$, that $\cM$ is finite for each of the $2M$ classes of lifts and nonempty for at least one (or the
same event for $\cM'$), and $\fd$ is the smallest of the lifts $D$, one for each class with
$\cM\ne\emptyset$, for which $\min\cM(\om;D)=0$ (respectively $\min\cM'(\om;D)=0$).

The proof is in Appendix~\ref{app:fold}. It runs \cite[Section~4]{P26} with $\kappa:=\mub(\cdot\mid\EZZ)$
in place of $\mub$, and two steps change. The image of the fold is a Gibbs measure by
Lemma~\ref{lem:FEmap}, applied with the reconstruction data of \cite[Section~4.4]{P26}; the tilt replaces
the symmetry $h\mapsto-h$, which made the source a maximiser of the pressure. The image has finitely
many infinite clusters by Lemmas~\ref{lem:growth} and~\ref{lem:cone}, which replace the sublinear
growth of \cite[Lemma~4.11]{P26}. In addition, the proposition is stated for simultaneous finite
modifications of $(\psi_1,\psi_2,n)$, because Section~\ref{sec:swap} uses it with the kernels
$\gb_\Lambda$; \cite{P26} needed modifications of one height function only, and the modifications of $n$
are treated in Appendix~\ref{app:robust}.

\section{No level with infinite clusters of both signs}\label{sec:swap}

\subsection{The statement}\label{subsec:levels}

\begin{theorem}[No level with infinite clusters of both signs]\label{thm:levels}
Let $c>1$ and $u\in(0,1)^2$, and let $\mu_1,\mu_2$ be phases of slope $u$, not necessarily distinct. Let
$\mub=\mu_1\otimes\mu_2\otimes\pi$ be the law of the gradient triple. Then $\mub$-almost surely
\[
I^+\cap I^-=\emptyset,\qquad I^+\ne\Z,\qquad I^-\ne\Z ,
\]
where $I^+$ and $I^-$ are computed in any lift of the gradient triple; these three events do not depend
on the lift.
\end{theorem}

In the notation of \cite[Section~8.5.1]{Sheffield}, the first statement corresponds to the almost sure
failure of the hypothesis $B^+>B^-+1$ of \cite[Theorem~8.6.1]{Sheffield}; for two smooth phases it becomes
$B^+-B^-\in\{0,1\}$, the condition in his definition of quasi-equivalence \cite[Section~8.6.1]{Sheffield}
(see Remark~\ref{rem:gap}). By (S5) the theorem leaves four possibilities, listed in
Corollary~\ref{cor:fourcases}: no infinite cluster at any level, or $I^+=(-\infty,\ell_+]$ and
$I^-=[\ell_-,\infty)$ with $\ell_+<\ell_-$, where one of the two sets may instead be empty. In \cite{P26}, for
two distinct phases of slope $(\frac12,\frac12)$, the event $\EZZ$ was shown to make both measures smooth
but was not excluded; Theorem~\ref{thm:levels} excludes it, together with every other pattern that has a
level in $I^+\cap I^-$, and it applies to two samples of one phase. The tools of Section~\ref{sec:tilt}
and the rest of this section prove it.

Sheffield excludes a level with infinite clusters of both signs by an \emph{infinite cluster swap}: one
exchanges the two samples on the complement of the infinite minus clusters of that level, and shows
that the result has the free energy of a Gibbs measure without being one
\cite[Theorem~8.6.1 and Section~8.6.2]{Sheffield}. We follow the same plan in the six-vertex setting. The
swapped measure is a Gibbs measure by Lemma~\ref{lem:FEmap}; it has two infinite minus clusters at one
level; and a Gibbs measure of this kind has at most one (Lemma~\ref{lem:unique}). The swap needs a level
that is singled out in a translation-covariant way, and the measure it is applied to is then a product
conditioned on an event, which is why Lemma~\ref{lem:FEmap} was stated for such sources.

\subsection{Uniqueness of the infinite cluster}\label{subsec:unique}

This is \cite[Lemma~8.5.6]{Sheffield} in our setting. His proof is a finite-energy merging step followed
by the argument of Burton and Keane~\cite{BurtonKeane}; with open bridges, the merging step is the
modification used in the proof of \cite[Lemma~4.12]{P26}. The first lemma is standard
(compare \cite[Lemma~3.2.2]{Sheffield}); its proof is in Appendix~\ref{app:standard}.

\begin{lemma}[Ergodic components are Gibbs]\label{lem:ergcomp}
Let $Q$ be a translation-invariant probability measure on $\Om$ with $Q\gb_\Lambda=Q$ for all finite
$\Lambda$. Then almost every ergodic component of $Q$ is invariant under $\gb_\Lambda$ for all finite
$\Lambda$.
\end{lemma}

In the next lemma $h_i:=2\psi_i-x_1-x_2$ are the heights of the two copies of a triple.

\begin{lemma}[At most one infinite cluster]\label{lem:unique}
Let $Q$ be a translation-invariant probability measure on $\Om$ with $Q\gb_\Lambda=Q$ for all finite
$\Lambda$, such that $Q$-almost surely $\liminf_{m\to\infty}(h_i(\pm me_j)-h_i(0))/m>-1$ for $i,j\in\{1,2\}$
and both signs. Then for every $\ell\in\Z$, $Q$-almost surely $G_\ell$ has at most one infinite plus
cluster and at most one infinite minus cluster.
\end{lemma}

\begin{proof}
The measure $Q\circ V_t^{-1}$ and the image of $Q$ under the exchange of the two copies satisfy the same
hypotheses, so it suffices to treat the plus clusters at level $0$; let $N$ be their number. The
hypotheses pass to almost every ergodic component of $Q$ (Lemma~\ref{lem:ergcomp}), so we may assume
that $Q$ is ergodic. Then $N$ is almost surely a constant in $\{0,1,\dots,\infty\}$.

\emph{$N=\infty$ is impossible.} This is \cite[Lemma~4.12]{P26}: its proof uses only translation
invariance, the invariance under the kernels $\gb_\Lambda$, and the finiteness of the set
$\{x:\ h_2(x)+|x|_1<A\}$ for every $A$, which holds by Lemma~\ref{lem:cone}.

\emph{$2\le N<\infty$ is impossible.} Choose $r$ such that with positive probability $\Lambda_r=[-r,r]^2$
meets all $N$ infinite plus clusters. We apply the modification step of the proof of
\cite[Lemma~4.12]{P26}. Let $A_0$ be the smallest even integer at least $\max_{\Lambda_r}h_1+2r+2$, let
$G(x):=A_0-|x|_1$ and $S_G:=\{x:\ G(x)\ge h_1(x)+2\}\supset\Lambda_r$. By Lemma~\ref{lem:cone} there is $r'$
such that with positive probability $\Lambda_r$ meets all $N$ clusters and $G\le h_2$ off $\Lambda_{r'}$; call
this event $\cA$. For $\om\in\cA$ let $m(\om)$ be the triple obtained by replacing $h_2$ with
$h_2\vee(G\wedge(h_1+2))$. As shown in \cite{P26}: $m(\om)$ is a triple that differs from $\om$ on faces of
$\Lambda_{r'}$ only, and $\gb_{\Lambda_{r'}}(\{m(\om)\}\mid\om)>0$; the set $S_G\cap\Lambda_{r'}$ is NN-connected
and consists of plus faces of $m(\om)$; every infinite plus cluster of $\om$ that meets $\Lambda_r$ is,
together with $S_G\cap\Lambda_{r'}$, contained in one plus cluster of $m(\om)$ (step~(2) there); and every
plus face of $m(\om)$ outside the finite set $S_G\cap\Lambda_{r'}$ is a plus face of $\om$, with the same
edges between such faces (step~(1) there). So $m(\om)$ has exactly one infinite plus cluster: the $N$
old ones are merged, and an infinite cluster of $m(\om)$ contains, after the removal of the finite set
$S_G\cap\Lambda_{r'}$, an infinite component, which lies in an infinite cluster of $\om$. Hence
\[
Q(N=1)\ \ge\ \int_{\cA}\gb_{\Lambda_{r'}}(\{m(\om)\}\mid\om)\,Q(\dd\om)\ >\ 0,
\]
which contradicts $N\ge2$ almost surely.
\end{proof}

\subsection{The swap}\label{subsec:R0}

Let $\om\in\Om$ have $0\in I^+(\om)\cap I^-(\om)$. Let $T^-(\om)$ be the union of the infinite minus
clusters at level $0$ and $A(\om):=F\setminus T^-(\om)$, and define
\[
R_0(\om):=\Sigma^0_{A(\om)}(\om),
\]
the swap at level $0$ of everything outside $T^-$. This is Sheffield's map of
\cite[Section~8.6.2]{Sheffield}; the faces with $D=0$ are not moved. For a box $\Lambda$ let
$\partial^*\Lambda$ be the set of faces of $\Lambda$ that are $*$-adjacent to its complement, and
$D^{\tr}:=\max(-1,\min(1,D))$.

\begin{lemma}[The infinite swap]\label{lem:R0}\leavevmode
\begin{enumerate}
\item[(a)] $R_0(\om)\in\Om$, $\tau_d(R_0\om)=\tau_d(\om)$ for all $d$, $\psi_1'+\psi_2'=\psi_1+\psi_2$, and
$G_0(R_0\om)=G_0(\om)$ as graphs, with the sign reversed exactly on the clusters contained in $A$. In
particular $R_0(\om)$ has at least two infinite minus clusters at level $0$. The map $R_0$ commutes
with translations.
\item[(b)] For a box $\Lambda$ let $X_\Lambda:=(\nabla\psi_1,\nabla\psi_2$ on $\Lambda$; $D^{\tr}$ on $\Lambda$;
$n_d$ for $d\subset\Lambda)$, let $Y_\Lambda$ be the same for $R_0(\om)$, and
$B_\Lambda:=(\ind{b\in T^-(\om)})_{b\in\partial^*\Lambda}$. Then \textup{(G1)--(G3)} of
Lemma~\ref{lem:FEmap} hold.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $A$ is a union of FK clusters at level $0$, together with faces where $D=0$, on which the swap is
trivial; so (S3) applies, the union being infinite. The image contains as minus clusters an old
infinite minus cluster, which was not swapped, and an old infinite plus cluster, which was.

(b) \emph{\textup{(G1)}, \textup{(G2)}.} Given the gradients on $\Lambda$, $D^{\tr}$ on $\Lambda$ is a function
of $\max(-1-\diam\Lambda,\min(1+\diam\Lambda,D(b_0)))$ for one face $b_0$ of $\Lambda$: if no face of $\Lambda$ has
$D=0$, the sign of $D$ is constant on $\Lambda$, because NN increments of $D$ are at most $1$ in absolute
value. So $D^{\tr}$ takes $O(\diam\Lambda)$ values. Since $0\in I^+\cap I^-$ for $\om$ and the sign of $D$
changes only through $0$, there are faces with $D=0$, and $D'=0$ at the same faces; the honest $D'$ is
recovered from the gradients and from $D'^{\tr}$ at such a face.

\emph{\textup{(G3)}.} $B_\Lambda$ takes at most $2^{|\partial^*\Lambda|}$ values. A block with a diagonal in the
box $\Lambda$ lies in $\Lambda$, so the restriction of $G_0(\om)$ to $\Lambda$, that is, the faces of $\Lambda$ with
$D^{\tr}\ne0$, the NN edges, and the open bridges $d\subset\Lambda$, is a function of $X_\Lambda$; and the same
graph is a function of $Y_\Lambda$, by~(a). The set $T^-\cap\Lambda$ consists of the faces of $\Lambda$ that
are joined in this graph, inside $\Lambda$, to a face $b\in\partial^*\Lambda$ with $B_\Lambda(b)=1$, as in
\cite[Lemma~4.4, Fact~2]{P26}: a path in an infinite cluster from a face of $\Lambda$ to the complement of
$\Lambda$ has a last face in $\Lambda$ before its first exit, and this face is in $\partial^*\Lambda$ and in
$T^-$. So $A\cap\Lambda$ is a function of $(X_\Lambda,B_\Lambda)$ and of $(Y_\Lambda,B_\Lambda)$, and on $\Lambda$ the
two patterns are exchanged by the involution $\Sigma^0_{A\cap\Lambda}$, with $n'_d=n_d+\chi_d/2$ for
$d\subset\Lambda$, where $\chi_d$ depends only on $D$ on the block of $d$ and on $A\cap d$. The weights and
the gradients of $\psi_1+\psi_2$ agree by~(a).
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:levels}}\label{subsec:prooflevels}

By (S7), $\mub(E_+\cup E_-)=0$. Once $I^+\cap I^-=\emptyset$ is known almost surely, $\{I^+=\Z\}\subset E_+$ and
$\{I^-=\Z\}\subset E_-$ up to null sets, which gives the last two assertions. It remains to prove that
$\mub(\Ecross)=0$ for
\[
\Ecross:=\{I^+\cap I^-\ne\emptyset\},
\]
a robust event by (S6). Suppose that $\mub(\Ecross)>0$.

\emph{Step 1: a canonical lift on an event on which level $0$ carries infinite clusters of both signs.}
We claim that there are a translation-invariant event $\Ebar$ of gradient triples, invariant under finite
modifications of the triple, with $\mub(\Ebar)>0$, and a lift $\fd$ on $\Ebar$ with the covariance
properties of Proposition~\ref{prop:fold}, such that the honest triple $\om^{\fd}:=(\psi_1,\psi_2,n)$ with
$D=\fd$ has $0\in I^+\cap I^-$.
\begin{itemize}
\item If $\mub(\Ecross\cap\Etop)>0$, take $\Ebar:=\Ecross\cap\Etop$ and $\fd:=D-\max I^+$, the lift with
$\max I^+=0$. Since $I^-$ is an up-set that meets $I^+=(-\infty,0]$, $0\in I^-$.
\item If $\mub(\Ecross\cap\Ebot)>0$, take symmetrically the lift with $\min I^-=0$.
\item Otherwise $\mub(\Ecross\setminus(\Etop\cup\Ebot))>0$. On this event $I^+$ and $I^-$ are nonempty,
$I^+$ is a down-set without maximum and $I^-$ an up-set without minimum, so $I^+=\Z=I^-$. Thus
$\mub(\EZZ)>0$, and we take $\Ebar:=\Ebar_0$ and $\fd$ from Proposition~\ref{prop:fold}; on $\EZZ$ every
level is in $I^+\cap I^-$.
\end{itemize}
In the first two cases the covariance of $\fd$ is (S6), as in (S10): a triple that is modified on
finitely many faces and diagonals, with honest difference $D+(\tilde\psi_2-\psi_2)-(\tilde\psi_1-\psi_1)$,
agrees with the old one off finitely many faces and diagonals and so has the same $I^+$ and $I^-$.

\emph{Step 2: the measure $Q$.} Let $Q$ be the law of $\om^{\fd}$ under $\kappa:=\mub(\cdot\mid\Ebar)$. It is
a probability measure on $\Om$ with $Q(0\in I^+\cap I^-)=1$. It is translation-invariant, because $\Ebar$
and $\mub$ are and $\fd$ commutes with translations. It is invariant under every $\gb_\Lambda$: the law
$\kappa$ is, as a law of gradient triples, because $\Ebar$ is unchanged by finite modifications; and
resampling the gradient triple in $\Lambda$ and then taking the lift $\fd$ is the same as applying the
honest kernel $\gb_\Lambda$ to $\om^{\fd}$, by the covariance of $\fd$, as in the proof of
\cite[Lemma~3.12]{P26}. Since $\gb_\Lambda$ resamples $\psi_1,\psi_2$ on $\Lambda$ and $n$ on $E(\Lambda)$ at
once, the covariance used here is the one under simultaneous finite modifications of
$(\psi_1,\psi_2,n)$: $\fd$ changes by $(\tilde\psi_2-\psi_2)-(\tilde\psi_1-\psi_1)$, whatever the change of
$n$. This is what Step~1 and Proposition~\ref{prop:fold} provide.

\emph{Step 3: the image is a Gibbs measure.} Let $Q':=Q\circ R_0^{-1}$. By Lemma~\ref{lem:R0} and
Lemma~\ref{lem:FEmap}, applied with $\cS=\Om$, $\Psh=Q$ and $R=R_0$, the measure $Q'$ is
translation-invariant and $Q'\gb_\Lambda=Q'$ for all finite $\Lambda$.

\emph{Step 4: contradiction.} The gradient marginals of $\kappa$ are $\mu_1$ and $\mu_2$, as in the
proof of Proposition~\ref{prop:fold}. So by Lemma~\ref{lem:growth}, $Q$-almost surely
$(h_i(\pm me_j)-h_i(0))/m\to\pm s_j$ and $D(\pm me_j)/m\to0$. In the image, $\psi_1'(x)$ and $\psi_2'(x)$ both lie in
$\{\psi_1(x),\psi_2(x)\}$, so $|h_i'(x)-h_i(x)|\le2|D(x)|$ and $(h_i'(\pm me_j)-h_i'(0))/m\to\pm s_j$, with
$|s_j|<1$. So $Q'$ satisfies the hypotheses of Lemma~\ref{lem:unique} and has almost surely at most one
infinite minus cluster at level $0$. By Lemma~\ref{lem:R0}(a) it has at least two. \qed

\section{Smooth or unique: proof of Theorem~\ref*{thm:dichotomy}}\label{sec:smooth}

Parts~(i) and~(ii) follow from Theorem~\ref{thm:levels} and the case distinction of \cite{P26}. Part~(iii)
passes from the product of two phases to pairs of extremal components; for these the sets $I^\pm$ are
deterministic, and a level without infinite plus clusters orders the two components.

\subsection{Parts (i) and (ii)}

\begin{corollary}[Four cases]\label{cor:fourcases}
Let $\mu_1,\mu_2$ be phases of slope $u\in(0,1)^2$. Then $\mub$-almost surely exactly one of the following
holds:
\begin{enumerate}
\item[($\alpha$)] $I^+=I^-=\emptyset$;
\item[($\beta$)] $I^+=(-\infty,\ell_+]$ and $I^-=[\ell_-,\infty)$ for integers $\ell_+<\ell_-$;
\item[($\gamma$)] $I^+=(-\infty,\ell_+]$ and $I^-=\emptyset$;
\item[($\delta$)] $I^+=\emptyset$ and $I^-=[\ell_-,\infty)$.
\end{enumerate}
If $\mub$ gives positive probability to $(\beta)\cup(\gamma)\cup(\delta)$, then $\mu_1$ and $\mu_2$ are
smooth. If $\mu_1\ne\mu_2$, then $(\alpha)$ has probability $0$.
\end{corollary}

\begin{proof}
$I^+$ is a down-set and $I^-$ an up-set by (S5), and Theorem~\ref{thm:levels} leaves these four cases. The
union $(\beta)\cup(\gamma)\cup(\delta)$ is $\Etop\cup\Ebot$, so (S10) applies. If $\mu_1\ne\mu_2$, then
$\mub(E_\emptyset)=0$ by (S8).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}(i)]
This is contained in Corollary~\ref{cor:fourcases}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}(ii)]
Uniqueness is (i). For extremality, let $\mu$ be a rough phase of slope $u$ and
$\mub=\mu\otimes\mu\otimes\pi$. By Corollary~\ref{cor:fourcases}, $\mub(E_\emptyset)=1$. Let $w$ be the
extremal decomposition of $\mu$ among gradient Gibbs measures \cite[Lemma~3.2.4]{Sheffield}. For
$w\otimes w$-almost every $(\kappa_1,\kappa_2)$, the measure $\kappa_1\otimes\kappa_2\otimes\pi$ gives
probability $1$ to $E_\emptyset$. The measures $\kappa_i$ need not be translation-invariant, but the first
claim of (S8) does not require it (Section~\ref{subsec:swaps}). With $E=E_\emptyset$ it gives
$\kappa_1\otimes\kappa_2(g\circ\Ex)=\kappa_1\otimes\kappa_2(g)$ for bounded local functions $g$ of the gradient
pair, so $\kappa_1=\kappa_2$. Two independent samples of $w$ thus coincide almost surely, so $w$ is a
point mass and $\mu$ is extremal.
\end{proof}

\begin{remark}[The slope $(\frac12,\frac12)$]\label{rem:zero}
Theorem~\ref{thm:dichotomy}(ii) is the six-vertex form of \cite[Lemma~8.7.1]{Sheffield}. With
\cite[Theorem~1.5]{P26}, which says that the plane measure is rough for $1\le c\le2$, it gives the
uniqueness theorem \cite[Theorem~1.2]{P26} again, and the extremality of the plane measure for
$1<c\le2$, which \cite{P26} also proves directly through tail triviality.
\end{remark}

\begin{remark}[A shorter route to (i) and (ii)]\label{rem:short}
Nothing in this paper relies on this remark. Parts~(i) and~(ii) of Theorem~\ref{thm:dichotomy} also follow
without Theorem~\ref{thm:levels}, hence without Section~\ref{sec:swap} and without
Appendix~\ref{app:robust}. Let $\mu_1,\mu_2$ be phases of slope $u$. By (S7), $\mub(E_+\cup E_-)=0$. If
$\mub(\Etop\cup\Ebot)>0$, both are smooth by (S10). If $\mub(\EZZ)>0$, Proposition~\ref{prop:fold} gives
$\Ebar_0$ and $\fd$, and (S9), in both versions, uses only translation invariance and finite modifications
of $\psi_2$, or of $\psi_1$, which are verified in \cite{P26}; so both are smooth. If $\mu_1\ne\mu_2$, (S8)
gives $\mub(E_\emptyset)=0$, and this proves~(i). If $\mu_1=\mu_2=\mu$ is rough, the same alternatives give
$\mub(E_\emptyset)=1$, and the extremality argument above goes through as written. Part~(iii) does use
Theorem~\ref{thm:levels}.
\end{remark}

\subsection{Extremal components: part (iii)}\label{subsec:components}

The next two lemmas concern extremal Gibbs measures on heights, with no invariance assumed. They are
the six-vertex forms of \cite[Lemma~8.5.3]{Sheffield} and of \cite[Lemmas~8.2.4 and~8.2.5]{Sheffield}, and
both are consequences of (S4).

\begin{lemma}[Domination from absent clusters]\label{lem:domination}
Let $\nu_1,\nu_2$ be extremal Gibbs measures on heights and $\Pp:=\nu_1\otimes\nu_2\otimes\pi$, a law on
$\Om$. Then $I^+$ and $I^-$ are $\Pp$-almost surely constant. If $\ell\notin I^+$, then
$\nu_2\lel\nu_1+\ell$. If $\ell\notin I^-$, then $\nu_1+\ell\lel\nu_2$.
\end{lemma}

\begin{proof}
The three factors are trivial on their tail $\sigma$-fields, hence so is $\Pp$ on the tail $\sigma$-field
of the triple: for decreasing sequences of $\sigma$-fields $\mathcal F^1_k,\mathcal F^2_k,\mathcal F^3_k$ with
$\mathcal F^1_1,\mathcal F^2_1,\mathcal F^3_1$ independent and a product $f=f_1f_2f_3$ of bounded functions of
the three components, $\E[f\mid\mathcal F^1_k\vee\mathcal F^2_k\vee\mathcal F^3_k]=\prod_i\E[f_i\mid\mathcal F^i_k]$
converges to
$\prod_i\E[f_i\mid\text{tail}]=\prod_i\E f_i$, and products span a dense set. The sets $I^\pm$ are unchanged
by finite modifications (S6), hence constant.

Let $\ell\notin I^+$, and let $\Theta_N$ swap, at level $\ell$, all FK clusters contained in $\Lambda_N$. By
(S4), $\gb_{\Lambda_N}(\Theta_N^{-1}(\cdot)\mid\om)=\gb_{\Lambda_N}(\cdot\mid\om)$, and $\Pp\gb_{\Lambda_N}=\Pp$, so
$\Pp\circ\Theta_N^{-1}=\Pp$. Write $\Theta_N(\om)=(\psi_1^\Theta,\psi_2^\Theta,n^\Theta)$. Then $\psi_2^\Theta$ has
law $\nu_2$, and $\psi_1+\ell$ has law $\nu_1+\ell$. At a face $x$: if $D(x)=\ell$, or $x$ lies in a swapped
cluster, then $\psi_2^\Theta(x)=\psi_1(x)+\ell$; if $x$ lies in a minus cluster that is not swapped, then
$\psi_2^\Theta(x)=\psi_2(x)<\psi_1(x)+\ell$. So, for fixed $k$, $\psi_2^\Theta\le\psi_1+\ell$ on $\Lambda_k$ unless a plus cluster
that meets $\Lambda_k$ is not contained in $\Lambda_N$. Since all plus clusters at level $\ell$ are finite, the
probability of this tends to $0$ as $N\to\infty$. For a bounded increasing function $f$ of the heights
on $\Lambda_k$,
\[
\nu_2(f)=\E f(\psi_2^\Theta)\le\E f(\psi_1+\ell)+2\|f\|_\infty\,\Pp\bigl(\psi_2^\Theta\not\le\psi_1+\ell\text{ on }\Lambda_k\bigr)
\ \longrightarrow\ (\nu_1+\ell)(f).
\]
The other statement is the same with the two copies exchanged.
\end{proof}

\begin{lemma}[Log-concavity]\label{lem:logconcave}
Let $\nu$ be an extremal Gibbs measure on heights and $x$ a face. Then $g(j):=\nu(\psi(x)=j)$ satisfies
$g(j)^2\ge g(j+k)\,g(j-k)$ for all $j\in\Z$ and $k\ge1$. Consequently $\psi(x)$ has moments of all orders
under $\nu$.
\end{lemma}

\begin{proof}
Let $\Lambda\ni x$ be finite, $\psi^0\in\Omega$, $k\ge1$, and $f(j):=\gamma_\Lambda(\psi(x)=j\mid\psi^0)$. Let
$\om=(\psi_1,\psi_2,n)$ have law $\gb_\Lambda(\cdot\mid(\psi^0,\psi^0+k,n^0))$ for some $n^0$; then
$\psi_1,\psi_2$ are independent with laws $\gamma_\Lambda(\cdot\mid\psi^0)$ and $\gamma_\Lambda(\cdot\mid\psi^0+k)$,
and $D=k>0$ off $\Lambda$. Let $\Theta$ swap the FK cluster of $x$ at level $0$ if it is contained in
$\Lambda$. By (S4), $\Theta$ preserves the law. A minus cluster contains no face outside $\Lambda$, so on
$\{D(x)<0\}$ the cluster of $x$ is contained in $\Lambda$, and $\Theta$ maps
$\{\psi_1(x)=j+k,\ \psi_2(x)=j\}$ injectively into $\{\psi_1(x)=j,\ \psi_2(x)=j+k\}$. Hence
$f(j+k)f(j-k)\le f(j)f(j)$. For extremal $\nu$,
$\gamma_{\Lambda_N}(\psi(x)=j\mid\psi^0)\to g(j)$ for $\nu$-almost every $\psi^0$
\cite[Lemma~3.2.3(1)]{Sheffield}, and the inequality passes to the limit.

The support of $f$ is an interval: if $\varphi,\varphi'$ are fillings with $\varphi(x)=j<j'=\varphi'(x)$, then
the functions $\varphi\vee(\varphi'-i)$, $0\le i\le j'-j$, are admissible by (S1), agree with $\psi^0$ off
$\Lambda$, and take the values $\max(j,j'-i)$ at $x$. So $f$ is log-concave in the usual sense, that is, it
has interval support and $f(j)^2\ge f(j+1)f(j-1)$; hence it is unimodal. Unimodality and the inequality
pass to the pointwise limit $g$, so the support of $g$ is an interval and the ratio $g(j+1)/g(j)$ is
nonincreasing on it. Since $g$ is summable, the ratio is eventually below $1$, and above $1$ towards
$-\infty$: $g$ has geometric tails.
\end{proof}

\begin{remark}\label{rem:interval}
In the proof of Lemma~\ref{lem:logconcave}, the inequalities with $k\ge2$ alone would not give the
geometric tails, since they are vacuous on a set without three-term arithmetic progressions; the
interval property of the finite-volume support is what is used.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}(iii)]
Let $w_i$ be the extremal decomposition of $\mu_i'$. The event $\{I^+\cap I^-\ne\emptyset\}\cup E_+\cup E_-$ is
invariant under every $V_t$, so its probability under $\mu_1'\otimes\mu_2'\otimes\pi$ equals its probability
under $\mub$, which is $0$ by Theorem~\ref{thm:levels}. Hence for $w_1\otimes w_2$-almost every
$(\nu_1,\nu_2)$ it has probability $0$ under $\nu_1\otimes\nu_2\otimes\pi$, where by
Lemma~\ref{lem:domination} the sets $I^\pm$ are constant; $I^+$ is a down-set, $I^-$ an up-set, and they
are disjoint. If $I^-=\emptyset$, Lemma~\ref{lem:domination} gives $\nu_1+\ell\lel\nu_2$ for every $\ell\in\Z$,
so $\nu_2(\psi(0)\ge t)\ge\nu_1(\psi(0)\ge t-\ell)\to1$ as $\ell\to\infty$, for every $t$, which is absurd. So
$I^-\ne\emptyset$, and likewise $I^+\ne\emptyset$. Put $\ell_+:=\max I^+<\ell_-:=\min I^-$. Then
$\ell_+\notin I^-$ and $\ell_++1\notin I^+$, so $\nu_1+\ell_+\lel\nu_2\lel\nu_1+\ell_++1$.
\end{proof}

\begin{remark}[The gap between $I^+$ and $I^-$]\label{rem:gap}
In the proof above, for a pair of smooth phases only case ($\beta$) of Corollary~\ref{cor:fourcases}
occurs, and $\ell_-\in\{\ell_++1,\ell_++2\}$: if $\ell_-\ge\ell_++2$, the level $\ell_++1$ is in neither set, so
$\nu_2=\nu_1+\ell_++1$ by Lemmas~\ref{lem:domination} and~\ref{lem:equalmeans}, and this cannot hold for two
different levels.
\end{remark}

\section{Offsets and the spectrum; irrational slopes}\label{sec:offsets}

Throughout this section and the next, $u\in(0,1)^2$ and $\mu$ is a smooth phase of slope $u$. We define
the offsets of its extremal components and its spectrum, following \cite[Section~8.7]{Sheffield}, and
prove Theorem~\ref{thm:irrational}. Offsets are defined here from the mean profiles of the components,
which Theorem~\ref{thm:dichotomy}(iii) keeps close to a plane. Two points need more care than in the
nearest-neighbour theory as written: the offset must be a measurable function of the gradient
configuration (Lemma~\ref{lem:lift}), and the step from equal spectra to equal phases is argued
differently (Section~\ref{subsec:irrationalproof} and Lemma~\ref{lem:equaloffsets}).

\subsection{Mean profiles and offsets}\label{subsec:profiles}

By Lemma~\ref{lem:logconcave} every extremal Gibbs measure $\nu$ on heights has a finite mean profile
$m_\nu(x)=\nu(\psi(x))$. Let $\mu'$ be a Gibbs measure on heights with gradient law $\mu$, and $w'$ its
extremal decomposition. Replacing each component $\nu$ by $\nu-\lfloor m_\nu(0)\rfloor$, a measurable
integer shift, gives a Gibbs measure $\mu^\circ$ on heights with gradient law $\mu$ whose extremal
decomposition $w^\circ$ is carried by components with $m_\nu(0)\in[0,1)$.

\begin{lemma}[Flatness]\label{lem:flat}
For $w^\circ$-almost every $\nu$, $|m_\nu(x)-u\cdot x|<2$ for all $x\in F$; and for
$w^\circ\otimes w^\circ$-almost every $(\nu,\nu')$, $\nu-1\lel\nu'\lel\nu+1$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:dichotomy}(iii) with $\mu_1=\mu_2=\mu$ and $\mu_1'=\mu_2'=\mu^\circ$, for almost every
pair there is $k$ with $\nu+k\lel\nu'\lel\nu+k+1$. Taking means at $0$ gives
$k\le m_{\nu'}(0)-m_\nu(0)\le k+1$, and the middle term lies in $(-1,1)$, so $k\in\{-1,0\}$ and
$\nu-1\lel\nu'\lel\nu+1$; hence $|m_\nu(x)-m_{\nu'}(x)|\le1$ for all $x$. Fix $\nu$ for which this holds for
almost every $\nu'$. Then $\psi(x)$ is $\mu^\circ$-integrable: $\psi(x)^+$ is increasing and $\psi(x)^-$
decreasing, so $\nu'(|\psi(x)|)\le\nu(|\psi(x)|)+2$ for almost every $\nu'$, by monotone truncation. So
$\bar m(x):=\int m_{\nu'}(x)\,w^\circ(\dd\nu')=\mu^\circ(\psi(x))$ is finite, $|m_\nu(x)-\bar m(x)|\le1$, and
$\bar m(x)-\bar m(0)=\mu(\psi(x)-\psi(0))=u\cdot x$ because $\mu$ has slope $u$. Since $\bar m(0)\in[0,1)$, we get
$|m_\nu(x)-u\cdot x|<2$.
\end{proof}

Call an extremal Gibbs measure $\nu$ on heights \emph{$u$-flat} if $\sup_x|m_\nu(x)-u\cdot x|<\infty$, and
define its \emph{offset}
\[
a(\nu):=\liminf_{N\to\infty}\frac1{|\Lambda_N|}\sum_{x\in\Lambda_N}\bigl(m_\nu(x)-u\cdot x\bigr),\qquad\Lambda_N=[-N,N]^2 .
\]

\begin{lemma}[Properties of the offset]\label{lem:offset}
For $u$-flat $\nu$:
\begin{enumerate}
\item[(a)] $a(\nu+k)=a(\nu)+k$ for $k\in\Z$;
\item[(b)] $\theta_v\nu$ is $u$-flat and $a(\theta_v\nu)=a(\nu)+u\cdot v$, for $v\in\Z^2$;
\item[(c)] if $\nu\lel\nu'$ are $u$-flat, then $a(\nu)\le a(\nu')$;
\item[(d)] if $\nu\lel\nu'\lel\nu+1$, then $a(\nu)\le a(\nu')\le a(\nu)+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (c) and (d) are immediate. (b) $m_{\theta_v\nu}(x)=m_\nu(x+v)$, so
\[
\frac1{|\Lambda_N|}\sum_{x\in\Lambda_N}\bigl(m_{\theta_v\nu}(x)-u\cdot x\bigr)
=u\cdot v+\frac1{|\Lambda_N|}\sum_{y\in\Lambda_N+v}\bigl(m_\nu(y)-u\cdot y\bigr),
\]
and the last average differs from the one over $\Lambda_N$ by at most
\[
|\Lambda_N|^{-1}\,|\Lambda_N\triangle(\Lambda_N+v)|\,\sup_y|m_\nu(y)-u\cdot y|\ \longrightarrow\ 0 .\qedhere
\]
\end{proof}

\subsection{The spectrum}\label{subsec:spectrum}

\begin{lemma}[Lifts of extremal components]\label{lem:classes}\leavevmode
\begin{enumerate}
\item[(a)] If $\nu$ is an extremal Gibbs measure on heights, then $\grad(\nu)$ is an extremal gradient
Gibbs measure.
\item[(b)] If $\nu,\nu''$ are extremal Gibbs measures on heights with $\grad(\nu)=\grad(\nu'')$, then
$\nu''=\nu+k$ for some $k\in\Z$.
\item[(c)] The image of $w^\circ$ under $\nu\mapsto\grad(\nu)$ is the extremal decomposition $w_\mu$ of the
gradient Gibbs measure $\mu$. In particular it does not depend on the choice of $\mu'$, and it is
invariant under every $\theta_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A tail event of the gradient field is a tail event of the height field, so $\grad(\nu)$ is trivial
on the gradient tail $\sigma$-field, hence extremal \cite[Lemma~3.2.1(2)]{Sheffield}.

(b) Put $\tilde\nu:=\frac13\sum_{j\in\Z}2^{-|j|}(\nu+j)$. Then $\nu''\ll\tilde\nu$: if $\tilde\nu(\mathcal N)=0$,
the shift-saturated set $\tilde{\mathcal N}:=\bigcup_j(\mathcal N+j)$ has
$\nu(\tilde{\mathcal N})\le\sum_j(\nu-j)(\mathcal N)=0$; and $\tilde{\mathcal N}$ is the preimage of a set of
gradient configurations, so $\nu''(\mathcal N)\le\nu''(\tilde{\mathcal N})=\nu(\tilde{\mathcal N})=0$. The
measures $\nu+j$ are extremal Gibbs measures. They are pairwise distinct, since their means at $0$ differ
(Lemma~\ref{lem:logconcave}), hence pairwise mutually singular on the tail $\sigma$-field
\cite[Lemma~3.2.1(2)]{Sheffield}: there are disjoint tail events $\mathcal T_j$ with
$(\nu+j)(\mathcal T_j)=1$. Since $\tilde\nu(\bigcup_j\mathcal T_j)=1$, $\nu''(\mathcal T_j)>0$ for some $j$, hence
$\nu''(\mathcal T_j)=1$ by tail triviality, and $\nu''\ll\tilde\nu(\cdot\cap\mathcal T_j)$, a multiple of $\nu+j$. Two extremal Gibbs measures that are not mutually
singular are equal.

(c) $\mu=\int\grad(\nu)\,w^\circ(\dd\nu)$ is a decomposition into extremal gradient Gibbs measures by~(a),
and the decomposition is unique \cite[Lemma~3.2.4]{Sheffield}. Since $\theta_v\mu=\mu$ and $\theta_v$ maps
extremal gradient Gibbs measures to extremal ones, $w_\mu$ is invariant under $\theta_v$.
\end{proof}

\begin{definition}[Spectrum]\label{def:spectrum}
By Lemma~\ref{lem:classes}(b),(c) and Lemma~\ref{lem:offset}(a), the number $a(\nu)\bmod1$ depends only on
$\grad(\nu)$, for $w^\circ$-almost every $\nu$. The \emph{spectrum} $\Spec(\mu)$ is the law of
$a(\nu)\bmod1\in\R/\Z$ when $\grad(\nu)$ has law $w_\mu$. For $w_\mu$-almost every extremal gradient
component we write $\hat\nu$ for its unique lift with $a(\hat\nu)\in[0,1)$, $\hat w$ for the law of
$\hat\nu$, and $\hat\mu:=\int\hat\nu\,\hat w(\dd\hat\nu)$, a Gibbs measure on heights with gradient law
$\mu$.
\end{definition}

The next lemma realises these objects as measurable functions of the gradient configuration. The lift
of a component is selected through the limit of the finite-volume specifications, which for an
extremal Gibbs measure returns the measure itself.

\begin{lemma}[Measurable selection of the lift]\label{lem:lift}
For a gradient configuration $\xi$ let $\psi^\xi$ be its lift with $\psi^\xi(0)=0$. Let $\cA$ be the
countable family of cylinder events $\{\psi(x)=k_x\text{ for }x\in W\}$, with $W\subset F$ finite and
$k\in\Z^W$. For $A\in\cA$ and $j\in\Z$ put $A+j:=\{\varphi+j:\varphi\in A\}\in\cA$, and for a measure $\nu$ on
$\Omega$ let $\nu-j$ be the law of $\psi-j$, so that $(\nu-j)(A)=\nu(A+j)$. Let $\cX$ be the set of $\xi$
such that
\begin{enumerate}
\item[(1)] for every $A\in\cA$ the limit $L(\xi)(A):=\lim_{N\to\infty}\gamma_{\Lambda_N}(A\mid\psi^\xi)$
exists;
\item[(2)] $\sum_{k\in\Z}L(\xi)(\{\psi(0)=k\})=1$;
\item[(3)] $\sum_k|k|\,L(\xi)(\{\psi(x)=k\})<\infty$ for every $x\in F$; and
\item[(4)] the offset $a(L(\xi))$, defined as in Section~\ref{subsec:profiles} from
$m(x):=\sum_kk\,L(\xi)(\{\psi(x)=k\})$, is finite.
\end{enumerate}
For $\xi\in\cX$, $L(\xi)$ is the probability measure on $\Omega$ with these finite-dimensional
probabilities, and we put
\[
\Xi(\xi):=a(L(\xi))\bmod1\in\R/\Z,\qquad\hat\nu(\xi):=L(\xi)-\lfloor a(L(\xi))\rfloor .
\]
Then:
\begin{enumerate}
\item[(i)] $\cX$ is measurable, $L(\xi)$ is well defined for $\xi\in\cX$, and $\Xi$ and $\hat\nu$ are
measurable, $\hat\nu$ with values in the probability measures on $\Omega$ with the $\sigma$-field
generated by $\nu\mapsto\nu(A)$, $A\in\cA$.
\item[(ii)] Let $(\nu,\psi)$ have the law $w^\circ(\dd\nu)\,\nu(\dd\psi)$, so that $\psi$ has law $\mu^\circ$
and $\xi:=\nabla\psi$ has law $\mu$. Almost surely $\xi\in\cX$, $L(\xi)=\nu-\psi(0)$,
$\Xi(\xi)=a(\nu)\bmod1$ and $\hat\nu(\xi)=\nu-\lfloor a(\nu)\rfloor$. In particular the law of $\Xi$ under
$\mu$ is $\Spec(\mu)$, the law of $\hat\nu(\xi)$ under $\mu$ is $\hat w$, and $a(\hat\nu(\xi))\in[0,1)$.
\item[(iii)] For every $v\in\Z^2$, $\mu$-almost surely $\theta_v\xi\in\cX$, $\Xi(\theta_v\xi)=\Xi(\xi)+u\cdot v$
and $\hat\nu(\theta_v\xi)=\theta_v\hat\nu(\xi)-\lfloor a(\hat\nu(\xi))+u\cdot v\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is a routine verification with Kolmogorov's extension theorem; it is given in
Appendix~\ref{app:standard}.

(ii) For $w^\circ$-almost every $\nu$, $\nu$ is an extremal Gibbs measure on heights with finite means
(Lemma~\ref{lem:logconcave}) and is $u$-flat (Lemma~\ref{lem:flat}), so $a(\nu)$ is finite; and
$\gamma_{\Lambda_N}(A\mid\psi)\to\nu(A)$ for every $A\in\cA$ and $\nu$-almost every $\psi$
(\cite[Lemma~3.2.3(1)]{Sheffield}; $\cA$ is countable). The specification commutes with adding constants,
so $\gamma_{\Lambda_N}(A\mid\psi-j)=\gamma_{\Lambda_N}(A+j\mid\psi)$ for $j\in\Z$. With $j=\psi(0)$,
$\psi^\xi=\psi-\psi(0)$ gives
\[
\gamma_{\Lambda_N}(A\mid\psi^\xi)\ \longrightarrow\ \nu(A+\psi(0))=(\nu-\psi(0))(A).
\]
These are the finite-dimensional probabilities of the probability measure $\nu-\psi(0)$ on $\Omega$,
which has finite means and the finite offset $a(\nu-\psi(0))=a(\nu)-\psi(0)$ (Lemma~\ref{lem:offset}(a)). So
$\xi\in\cX$, $L(\xi)=\nu-\psi(0)$, $\Xi(\xi)=a(\nu)-\psi(0)\bmod1=a(\nu)\bmod1$, and
$\hat\nu(\xi)=\nu-\psi(0)-\lfloor a(\nu)-\psi(0)\rfloor=\nu-\lfloor a(\nu)\rfloor$, whose offset
$a(\nu)-\lfloor a(\nu)\rfloor$ lies in $[0,1)$. Under $w^\circ$, $\grad(\nu)$ has law $w_\mu$
(Lemma~\ref{lem:classes}(c), which rests on the uniqueness of the extremal decomposition), $a(\nu)\bmod1$
has law $\Spec(\mu)$ by Definition~\ref{def:spectrum}, and $\nu-\lfloor a(\nu)\rfloor$ is the lift of
$\grad(\nu)$ with offset in $[0,1)$, whose law is $\hat w$.

(iii) Fix $v$ and use the coupling of~(ii). The lift of $\theta_v\xi=\nabla(\theta_v\psi)$ with value $0$ at
$0$ is $\psi^{\theta_v\xi}=\theta_v\psi-\psi(v)$. The specification is translation-invariant:
$\gamma_{\Lambda_N}(\cdot\mid\theta_v\varphi)=\theta_v\gamma_{\Lambda_N+v}(\cdot\mid\varphi)$. For $w^\circ$-almost every
$\nu$ and $\nu$-almost every $\psi$, $\gamma_{\Lambda_N+v}(A\mid\psi)\to\nu(A)$ for every $A\in\cA$. This is
\cite[Lemma~3.2.3(1)]{Sheffield} along the increasing sequence of boxes $\Lambda_N+v$; directly, by the
DLR equations $\gamma_{\Lambda_N+v}(A\mid\cdot)=\nu(A\mid\mathcal F_{(\Lambda_N+v)^c})$ $\nu$-almost surely, where
$\mathcal F_{\Lambda^c}$ is generated by the heights off $\Lambda$; this is a reverse martingale in $N$, and
it converges almost surely to $\nu(A\mid\text{tail})=\nu(A)$, by the tail triviality of the extremal
measure $\nu$. Since $\theta_v^{-1}$ maps $\cA$ onto $\cA$,
\[
\gamma_{\Lambda_N}(A\mid\psi^{\theta_v\xi})=\gamma_{\Lambda_N+v}\bigl(\theta_v^{-1}(A+\psi(v))\mid\psi\bigr)
\ \longrightarrow\ (\theta_v\nu)(A+\psi(v))=(\theta_v\nu-\psi(v))(A).
\]
By Lemma~\ref{lem:offset}(b), $\theta_v\nu$ is $u$-flat with $a(\theta_v\nu)=a(\nu)+u\cdot v$, and it has
finite means. So $\theta_v\xi\in\cX$, $L(\theta_v\xi)=\theta_v\nu-\psi(v)$,
$\Xi(\theta_v\xi)=a(\nu)+u\cdot v\bmod1=\Xi(\xi)+u\cdot v$, and
\begin{align*}
\hat\nu(\theta_v\xi)&=\theta_v\nu-\lfloor a(\nu)+u\cdot v\rfloor
=\theta_v\bigl(\nu-\lfloor a(\nu)\rfloor\bigr)-\bigl(\lfloor a(\nu)+u\cdot v\rfloor-\lfloor a(\nu)\rfloor\bigr)\\
&=\theta_v\hat\nu(\xi)-\lfloor a(\hat\nu(\xi))+u\cdot v\rfloor .\qedhere
\end{align*}
\end{proof}

\begin{lemma}[The spectrum is invariant and ergodic]\label{lem:spectrum}
$\Spec(\mu)$ is invariant under the rotations $t\mapsto t+u\cdot v$, $v\in\Z^2$, and ergodic for this action
of $\Z^2$. If $u$ has an irrational coordinate, $\Spec(\mu)$ is Lebesgue measure on $\R/\Z$. If
$u\in\Q^2$, $\Spec(\mu)$ is the uniform measure on a coset of $G_u$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:classes}(c) the law $w_\mu$ is invariant under $\theta_v$,
$\grad(\theta_v\nu)=\theta_v\grad(\nu)$, and $a(\theta_v\nu)=a(\nu)+u\cdot v$ by Lemma~\ref{lem:offset}(b);
this gives the invariance. For ergodicity, the map $\Xi$ of Lemma~\ref{lem:lift} from gradient
configurations to $\R/\Z$ is measurable, it intertwines $\theta_v$ with the rotation by $u\cdot v$
$\mu$-almost surely (Lemma~\ref{lem:lift}(iii)), and its image measure is $\Spec(\mu)$
(Lemma~\ref{lem:lift}(ii)). A factor of an ergodic system is ergodic: if $B\subset\R/\Z$ is invariant under
all these rotations, then $\Xi^{-1}(B)$ is invariant under every $\theta_v$ up to $\mu$-null sets, so
$\Spec(\mu)(B)=\mu(\Xi^{-1}(B))\in\{0,1\}$. An irrational rotation has Lebesgue measure as its only invariant
probability measure. If $u\in\Q^2$, $G_u$ is a finite subgroup of $\R/\Z$, and the ergodic invariant
probability measures of its action by rotations are the uniform measures on its cosets.
\end{proof}

This is the six-vertex form of \cite[Lemma~8.4.2 and Corollaries~8.7.4, 8.7.7]{Sheffield}. With the full
group $\Z^2$ of translations, $G_u$ is never trivial at an interior slope, so a smooth phase is never
extremal.

\subsection{Proof of Theorem~\ref*{thm:irrational}}\label{subsec:irrationalproof}

Existence is Lemma~\ref{lem:existence}. Let $\mu_1\ne\mu_2$ be phases of slope $u$, where $u$ has an
irrational coordinate. By Theorem~\ref{thm:dichotomy}(i) both are smooth. Let $\hat w_i,\hat\mu_i$ be as
in Definition~\ref{def:spectrum}. By Lemma~\ref{lem:spectrum}, $a(\hat\nu)$ is uniform on $[0,1)$ under each
$\hat w_i$.

Fix a bounded increasing local function $f$. For Borel sets $B\subset[0,1)$ put
\[
\Phi_i(B):=\int\ind{a(\hat\nu)\in B}\,\hat\nu(f)\,\hat w_i(\dd\hat\nu) .
\]
This is a finite signed measure with $|\Phi_i(B)|\le\|f\|_\infty|B|$, so it is absolutely continuous with
respect to Lebesgue measure, with a bounded density $\bar f_i$. In words, $\bar f_i(t)$ is the mean of $f$
in the component of $\mu_i$ with offset $t$.

\emph{Claim: for Lebesgue-almost every $(t,t')$ with $t<t'$, $\bar f_1(t)\le\bar f_2(t')$ and
$\bar f_2(t)\le\bar f_1(t')$.} By
Theorem~\ref{thm:dichotomy}(iii), for $\hat w_1\otimes\hat w_2$-almost every $(\hat\nu_1,\hat\nu_2)$ there is
$k$ with $\hat\nu_1+k\lel\hat\nu_2\lel\hat\nu_1+k+1$, and then
$a(\hat\nu_1)+k\le a(\hat\nu_2)\le a(\hat\nu_1)+k+1$ by Lemma~\ref{lem:offset}. If
$a(\hat\nu_1)<a(\hat\nu_2)$, the difference lies in $(0,1)$, so $k=0$ and $\hat\nu_1(f)\le\hat\nu_2(f)$. Let
$B_1,B_2\subset[0,1)$ be intervals with $\sup B_1\le\inf B_2$. The pairs with $a(\hat\nu_1)=a(\hat\nu_2)$,
which can occur only at a common endpoint of $B_1$ and $B_2$, form a $\hat w_1\otimes\hat w_2$-null set,
because $a(\hat\nu_1)$ is uniform on $[0,1)$ under $\hat w_1$ and so has no atoms. Hence
\[
0\le\iint\ind{a(\hat\nu_1)\in B_1,\ a(\hat\nu_2)\in B_2}\bigl(\hat\nu_2(f)-\hat\nu_1(f)\bigr)\,\dd\hat w_1\,\dd\hat w_2
=|B_1|\,\Phi_2(B_2)-|B_2|\,\Phi_1(B_1),
\]
so the mean of $\bar f_1$ over $B_1$ is at most the mean of $\bar f_2$ over $B_2$. Lebesgue differentiation
gives $\bar f_1(t)\le\bar f_2(t')$ at Lebesgue points $t<t'$. The other inequality is the same with the roles
exchanged: if $a(\hat\nu_2)<a(\hat\nu_1)$, then $k=-1$ and $\hat\nu_2\lel\hat\nu_1$.

Let $\mathcal P$ be the set of common Lebesgue points of $\bar f_1$ and $\bar f_2$; it has full measure. For
$t<r<t'$ in $\mathcal P$, $\bar f_1(t)\le\bar f_2(r)\le\bar f_1(t')$, so $\bar f_1$ is nondecreasing on
$\mathcal P$, and so is $\bar f_2$. For $t\in\mathcal P$,
\[
\sup_{r<t,\ r\in\mathcal P}\bar f_1(r)\ \le\ \bar f_2(t)\ \le\ \inf_{r>t,\ r\in\mathcal P}\bar f_1(r),
\]
and the two outer terms coincide with $\bar f_1(t)$ except for countably many $t$. So $\bar f_1=\bar f_2$
almost everywhere, $\Phi_1=\Phi_2$, and in particular
$\hat\mu_1(f)=\Phi_1([0,1))=\Phi_2([0,1))=\hat\mu_2(f)$. This holds for all bounded increasing local $f$,
hence $\hat\mu_1=\hat\mu_2$ by the $\pi$-system argument of Lemma~\ref{lem:equalmeans}, and
$\mu_1=\mu_2$, a contradiction. \qed

\medskip
Irrationality is used once: it makes both spectra equal to Lebesgue measure, in particular equal and
without atoms. Sheffield's proof of the corresponding step \cite[Theorem~8.7.5]{Sheffield} conditions the
product $\mu_1\times\mu_2$ on offsets that are close, passes to a limit of minimal specific free energy,
and applies his Theorem~8.6.1 to this limit, which is not a product measure. The argument above uses
Theorem~\ref{thm:dichotomy}(iii) only for the product itself.

\section{Rational slopes: proof of Theorem~\ref*{thm:structure}}\label{sec:rationalstructure}

Let $u\in(0,1)^2\cap\Q^2$. The group $G_u$ is the image of the homomorphism $v\mapsto u\cdot v\bmod1$ from
$\Z^2$ to $\R/\Z$, a finite subgroup, hence equal to $\frac1n\Z/\Z$ for its order $n$; and $n\ge2$ because
$u\notin\Z^2$. By Lemma~\ref{lem:spectrum}, the spectrum of a smooth phase $\mu$ of slope $u$ is the
uniform measure on a coset $t_\mu+G_u$, which is the first statement of Theorem~\ref{thm:structure}. The
spectrum now has atoms, so the interlacing argument of Section~\ref{subsec:irrationalproof} gives
nothing. In its place, two independent components have equal offsets with positive probability, and on
that event they can be compared by the ergodic theorem.

\begin{lemma}[Equal offsets force equal components]\label{lem:equaloffsets}
Let $\mu_1,\mu_2$ be smooth phases of slope $u\in(0,1)^2\cap\Q^2$ with the same coset $t+G_u$, possibly
$\mu_1=\mu_2$. Then for $\hat w_1\otimes\hat w_2$-almost every $(\hat\nu_1,\hat\nu_2)$ with
$a(\hat\nu_1)=a(\hat\nu_2)$, we have $\hat\nu_1=\hat\nu_2$.
\end{lemma}

\begin{proof}
Let $\xi_1,\xi_2$ be independent gradient configurations with laws $\mu_1,\mu_2$, and
$\hat\nu_i:=\hat\nu(\xi_i)$ the lift of the component of $\xi_i$ with offset in $[0,1)$, where
$\hat\nu(\cdot)$ is the measurable map of Lemma~\ref{lem:lift}, the same map for $\mu_1$ and $\mu_2$. The
event
\[
\cG:=\{a(\hat\nu(\xi_1))=a(\hat\nu(\xi_2))\}=\{\Xi(\xi_1)=\Xi(\xi_2)\}
\]
is measurable. It has probability $1/n$, because $\Xi(\xi_1)$ and $\Xi(\xi_2)$ are independent and uniform
on the common coset $t+G_u$ of $n$ points (Lemmas~\ref{lem:lift}(ii) and~\ref{lem:spectrum}). It is
invariant under the diagonal translations up to a null set, because both offsets move by $u\cdot v$
modulo $1$ (Lemma~\ref{lem:lift}(iii)). Let $\varkappa:=(\mu_1\otimes\mu_2)(\cdot\mid\cG)$, a
translation-invariant probability measure.

On $\cG$, Theorem~\ref{thm:dichotomy}(iii) gives $k$ with
$\hat\nu_1+k\lel\hat\nu_2\lel\hat\nu_1+k+1$, and equal offsets give $k\in\{-1,0\}$: either
$\hat\nu_1\lel\hat\nu_2$ or $\hat\nu_2\lel\hat\nu_1$. Put
\[
g(\xi_1,\xi_2):=|m_{\hat\nu_2}(0)-m_{\hat\nu_1}(0)|\le1 .
\]
For $v\in\Z^2$, the lift with offset in $[0,1)$ of the component of $\theta_v\xi_i$ is $\theta_v\hat\nu_i-j$
with $j=\lfloor a(\hat\nu_i)+u\cdot v\rfloor$ (Lemma~\ref{lem:lift}(iii)), the same integer for $i=1,2$ on
$\cG$. Hence $g\circ\theta_v=|m_{\hat\nu_2}(v)-m_{\hat\nu_1}(v)|$. By the ergodic theorem,
\[
\frac1{|\Lambda_N|}\sum_{v\in\Lambda_N}g\circ\theta_v\ \longrightarrow\ \bar g:=\E_\varkappa[g\mid\cI]\qquad\text{almost surely,}
\]
with $\cI$ the invariant $\sigma$-field. On $\{\hat\nu_1\lel\hat\nu_2\}$ the left side is $x_N-y_N$, with
$x_N$ and $y_N$ the averages over $\Lambda_N$ of $m_{\hat\nu_2}(v)-u\cdot v$ and of
$m_{\hat\nu_1}(v)-u\cdot v$, and $\liminf x_N=a(\hat\nu_2)=a(\hat\nu_1)=\liminf y_N$; since $x_N-y_N$
converges, its limit is $0$. The same holds on $\{\hat\nu_2\lel\hat\nu_1\}$. So $\bar g=0$,
$\E_\varkappa g=0$, and $g\circ\theta_v=0$ for all $v$ almost surely, that is
$m_{\hat\nu_1}=m_{\hat\nu_2}$. Lemma~\ref{lem:equalmeans} gives $\hat\nu_1=\hat\nu_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:structure}]
Apply Lemma~\ref{lem:equaloffsets} with $\mu_1=\mu_2=\mu$. For each of the $n$ values
$t'\in(t_\mu+\frac1n\Z)\cap[0,1)$, two independent samples of $\hat w(\cdot\mid a=t')$ coincide almost
surely, so $\hat w(\cdot\mid a=t')$ is a point mass at an extremal Gibbs measure $\nu^{(t')}$, and
\[
\hat\mu=\frac1n\sum_{t'}\nu^{(t')} .
\]
Extend the family by $\nu^{(t'+k)}:=\nu^{(t')}+k$, $k\in\Z$; then $a(\nu^{(t)})=t$ for all
$t\in t_\mu+\frac1n\Z$. If $t'<t''$ are in the coset and in $[0,1)$, Theorem~\ref{thm:dichotomy}(iii) and
the offsets give $\nu^{(t')}\lel\nu^{(t'')}\lel\nu^{(t')}+1$, as in Section~\ref{subsec:irrationalproof}; using
$\nu^{(t'')}\lel\nu^{(t')}+1=\nu^{(t'+1)}$ and transitivity, this gives the ordering of
Theorem~\ref{thm:structure} for all pairs of points of the coset. The law $w_\mu$ has exactly $n$ atoms $\grad(\nu^{(t')})$, each of
mass $1/n$, and it is invariant under $\theta_v$. So $\theta_v\nu^{(t')}$ has the gradient law of some
$\nu^{(t'')}$, equals $\nu^{(t'')}+k$ by Lemma~\ref{lem:classes}(b), and $t''+k=t'+u\cdot v$ by
Lemma~\ref{lem:offset}(b): $\theta_v\nu^{(t)}=\nu^{(t+u\cdot v)}$. Finally, if $\mu_1,\mu_2$ are smooth phases
of slope $u$ with the same coset, Lemma~\ref{lem:equaloffsets} shows that the atoms of $\hat w_1$ and
$\hat w_2$ at each $t'$ coincide, so $\hat\mu_1=\hat\mu_2$ and $\mu_1=\mu_2$.
\end{proof}

Theorem~\ref{thm:structure} is the six-vertex form of
\cite[Corollary~8.7.7 and Theorems~8.7.5, 8.7.9]{Sheffield}. It uses no planarity, and it does not
constrain $t_\mu$.

\section{Rational slopes for \texorpdfstring{$1<c\le\sqrt2$}{1<c<=sqrt2}: proof of Theorem~\ref*{thm:rational}}\label{sec:planar}

Sheffield's Chapter~9 derives a contradiction from two extremal Gibbs measures
$\nu_1\lel\nu_2\lel\nu_1+1$ of a two-dimensional nearest-neighbour model: the infinite cluster $T_0^+$ of
$\{\psi_2>\psi_1\}$ and the infinite cluster $T_1^-$ of $\{\psi_2<\psi_1+1\}$ are disjoint connected subsets
of the plane, monotone in the configuration, and the FKG inequality together with translation
invariance forbids this \cite[Theorem~9.3.1]{Sheffield}. With diagonal interactions the two clusters
are connected through bridges and can cross each other. The observation of this section is that they
can cross only at blocks where $D$ is a checkerboard, that the two crossing bridges belong to
different levels, that the swap identities at different levels may use different residual fields, and
that for $q=c^{-2}\ge\frac12$ these fields can be coupled so that the two bridges of a block are never both
open (Figure~\ref{fig:planar}).

\begin{figure}[tp]
\centering
\begin{tikzpicture}[font=\footnotesize, line width=0.5pt]
\begin{scope}[x=0.85cm, y=0.85cm]
\foreach \i in {0,1,2,3}{\draw[black!55] (\i,0) -- (\i,3); \draw[black!55] (0,\i) -- (3,\i);}
\foreach \i in {0,1,2}{\foreach \j in {0,1,2}{
  \draw[black!55] (\i,\j) -- (\i+1,\j+1); \draw[black!55] (\i+1,\j) -- (\i,\j+1);}}
\foreach \i in {0,1,2,3}{\foreach \j in {0,1,2,3}{\fill (\i,\j) circle (1.7pt);}}
\foreach \i in {0,1,2}{\foreach \j in {0,1,2}{\filldraw[fill=white] (\i+0.5,\j+0.5) circle (1.7pt);}}
\node at (1.5,-0.75) {(a) the triangulation $\Tri$};
\end{scope}
\begin{scope}[shift={(4.5cm,0.03cm)}, x=1.25cm, y=1.25cm]
\fill[black!14] (0,0) rectangle (1,1);
\fill[black!14] (1,1) rectangle (2,2);
\draw[black!45, step=1] (0,0) grid (2,2);
\draw[line width=1.5pt] (0.5,0.5) -- (1.5,1.5);
\draw[line width=1.5pt, dash pattern=on 3pt off 2pt] (1.5,0.5) -- (0.5,1.5);
\node[right] at (1.5,1.42) {$d$};
\node[right] at (1.5,0.58) {$d^\perp$};
\node at (0.5,0.18) {$D=1$};
\node at (1.5,1.82) {$D=1$};
\node at (1.5,0.18) {$D=0$};
\node at (0.5,1.82) {$D=0$};
\filldraw[fill=white] (1,1) circle (2.2pt);
\node at (1,-0.52) {(b) a checkerboard block};
\end{scope}
\begin{scope}[shift={(8.6cm,1.3cm)}, x=5.2cm, y=1cm]
\draw (0,0) -- (1,0);
\foreach \t/\lab in {0/$0$, 0.38/$1-q$, 0.62/$q$, 1/$1$}{
  \draw (\t,0.09) -- (\t,-0.09); \node[below] at (\t,-0.1) {\lab};}
\draw[line width=1.5pt] (0,0.32) -- (0.38,0.32);
\node[above, align=center] at (0.19,0.36) {level $0$: bridge\\ on $d$ open};
\draw[line width=1.5pt, dash pattern=on 3pt off 2pt] (0.62,0.32) -- (1,0.32);
\node[above, align=center] at (0.81,0.36) {level $1$: bridge\\ on $d^\perp$ open};
\node at (0.5,-1.92) {(c) the variable $U_d$, for $q\ge\frac12$};
\end{scope}
\end{tikzpicture}
\caption{The planar coupling of Section~\ref{sec:planar}. (a) The triangulation $\Tri$: black dots are faces,
white dots are block centres; a block centre is joined to the four faces of its block. (b) A block on
which the difference $D$ is a checkerboard, $1$ on the diagonal $d$ and $0$ on $d^\perp$. The plus
cluster at level $0$ can use the bridge on $d$ (solid) and the minus cluster at level $1$ the bridge
on $d^\perp$ (dashed), and the two cross at the block centre; these are the only places where the two
clusters can cross. (c) One uniform variable $U_d$ decides both: the residual energy used at level $0$
is $n^0_d=\qf(U_d)$, which vanishes for $U_d<1-q$, and the one used at level $1$ is
$n^1_{d^\perp}=\qf(1-U_d)$, which vanishes for $U_d>q$. For $q=c^{-2}\ge\frac12$ the two intervals are
disjoint, so the two bridges are never both open, and the block centre can be given to one of the two
clusters (Lemma~\ref{lem:Gamma}). For $q<\frac12$ they overlap.}
\label{fig:planar}
\end{figure}

\subsection{The planar structure}\label{subsec:Gamma}

Let $\mathsf V$ be the set of block centres, that is, of the vertices of the square lattice whose faces
are $F$, and let $\Tri$ be the graph with vertex set $F\cup\mathsf V$ whose edges are the NN-adjacent pairs
of faces and the pairs $\{x,\mathsf v\}$ with $x$ one of the four faces of the block centred at $\mathsf v$. Drawn with straight
segments between the centres of the faces and the block centres, $\Tri$ is a planar triangulation, each
triangle consisting of two NN-adjacent faces and one of the two block centres next to them; it is
locally finite and invariant under $\Z^2$.

Let $\qf:[0,1)\to\Z_{\ge0}$ be the quantile function of $\pi_0$: $\qf(t)=j$ if and only if
$1-q^j\le t<1-q^{j+1}$; in particular $\qf(t)=0$ if and only if $t<1-q$. Given a family
$U=(U_d)_{d\in\Diag}\in(0,1)^{\Diag}$, put
\[
n^0_d:=\qf(U_d),\qquad n^1_d:=\qf(1-U_{d^\perp}).
\]
If the $U_d$ are independent and uniform, then $n^0$ has law $\pi$ and $n^1$ has law $\pi$, because
$d\mapsto d^\perp$ is a bijection of $\Diag$; they are not independent of each other.

For an honest pair with difference $D$, and for $U$, define the \emph{site configuration}
$\Gamma=\Gamma(D,U)\subset F\cup\mathsf V$:
\begin{itemize}
\item a face $x$ is in $\Gamma$ if and only if $D(x)\ge1$;
\item a block centre $\mathsf v$ is in $\Gamma$ if and only if its block has a diagonal $d$ such that $D\ge1$ on
both faces of $d$ and, in addition, at least one of the following holds: $D\ge1$ on some face of
$d^\perp$; $U_d<1-q$.
\end{itemize}
A \emph{$\Gamma$-cluster} is a component of the subgraph of $\Tri$ induced on $\Gamma$, and $\Gamma^c$ is the
complement $(F\cup\mathsf V)\setminus\Gamma$.

\begin{lemma}[The site configuration]\label{lem:Gamma}\leavevmode
\begin{enumerate}
\item[(a)] $\Gamma$ is nondecreasing in $D$ and nonincreasing in $U$.
\item[(b)] The $\Gamma$-clusters, intersected with $F$, are exactly the plus FK clusters at level $0$ of the
triple $(\psi_1,\psi_2,n^0)$.
\item[(c)] Let $q\ge\frac12$. If $d'$ is an open bridge of the minus graph at level $1$ of the triple
$(\psi_1,\psi_2,n^1)$, then the centre of its block is not in $\Gamma$. Consequently every minus FK cluster
at level $1$ of $(\psi_1,\psi_2,n^1)$ is contained in one cluster of $\Gamma^c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each condition in the definition is monotone in the stated direction.

(b) The faces of $\Gamma$ are the plus faces at level $0$, and the NN edges agree. Let $\mathsf v\in\Gamma$
through the diagonal $d=\{x,y\}$. If some face $z$ of $d^\perp$ has $D(z)\ge1$, then $x,z,y$ is an NN path in
$\Gamma$, and $\mathsf v$ adds no connection among the faces of its block with $D\ge1$: the fourth face, if it is
in $\Gamma$, is NN-adjacent to $x$. Otherwise $D\le0$ on $d^\perp$ and $D\ge1$ on $d$, so by (S2) $D=1$ on
$d$ and $D=0$ on $d^\perp$: $d$ is a $0$-saddle of sign $+$, and $U_d<1-q$ means $n^0_d=0$, an open
bridge. Conversely an open bridge $d$ of the plus graph at level $0$ puts the centre of its block in
$\Gamma$. A centre $\mathsf v\in\Gamma$ is adjacent only to faces of its block, so it joins exactly the faces
just described.

(c) An open bridge $d'$ at level $1$ of sign $-$ has $D=0$ on $d'$, $D=1$ on $d:=d'^\perp$, and
$n^1_{d'}=\qf(1-U_d)=0$, that is $U_d>q\ge1-q$. Let $\mathsf v$ be the centre of the block. The diagonal $d$
fails the condition for $\mathsf v\in\Gamma$, because no face of $d^\perp=d'$ has $D\ge1$ and $U_d\ge1-q$;
and $d'$ fails it because $D=0$ on $d'$. So $\mathsf v\notin\Gamma$, and the two faces of $d'$, which are not
in $\Gamma$, are joined through $\mathsf v$ in $\Gamma^c$.
The NN edges between minus faces at level $1$ are edges of $\Tri$ between faces not in $\Gamma$.
\end{proof}

For $q<\frac12$, part~(c) fails with positive probability at every checkerboard block: both bridges are
open when $q<U_d<1-q$.

\subsection{The FKG inequality}\label{subsec:FKG}

The next lemma is \cite[Lemma~9.2.1]{Sheffield} for the six-vertex potential. It is where $c\ge1$ enters
as the convexity of the diagonal interaction.

\begin{lemma}[FKG for extremal Gibbs measures]\label{lem:FKG}
Let $c\ge1$ and let $\nu$ be an extremal Gibbs measure on heights. Then $\nu(fg)\ge\nu(f)\nu(g)$ for
bounded increasing local functions $f,g$.
\end{lemma}

\begin{proof}
Fix a finite $\Lambda$ and $\psi^0\in\Omega$. The admissible fillings of $\Lambda$ form a finite distributive
lattice by (S1). Up to a constant, the weight is $\prod c^{\sa(\psi;d)}$ over the diagonals that meet
$\Lambda$. For a diagonal $d=\{x,y\}$, $\sa(\psi;d)=\ind{\delta=0}$ with
$\delta:=\psi(y)-\psi(x)-\varepsilon_d\in\{-1,0,1\}$ for a fixed $\varepsilon_d\in\{0,1\}$, and
$-\log c\cdot\ind{\delta=0}$ is convex on $\{-1,0,1\}$ because $c\ge1$. For $\psi,\psi'$ put
$(\alpha,\beta)=(\psi(x),\psi(y))$ and $(\alpha',\beta')=(\psi'(x),\psi'(y))$. If the two pairs are ordered
coordinatewise, the pair of differences for $(\psi\vee\psi',\psi\wedge\psi')$ is the same as for $(\psi,\psi')$.
If not, say $\alpha\ge\alpha'$ and $\beta\le\beta'$, the new differences $\beta'-\alpha$ and $\beta-\alpha'$ lie
between the old ones $\beta-\alpha\le\beta'-\alpha'$ and have the same sum, so by convexity
$\sa(\psi\vee\psi';d)+\sa(\psi\wedge\psi';d)\ge\sa(\psi;d)+\sa(\psi';d)$. Hence the weight is log-supermodular,
and the theorem of Fortuin, Kasteleyn and Ginibre~\cite{FKG} gives positive association under
$\gamma_\Lambda(\cdot\mid\psi^0)$. For extremal $\nu$, $\gamma_{\Lambda_N}(f\mid\psi^0)\to\nu(f)$ for $\nu$-almost
every $\psi^0$ and local $f$ \cite[Lemma~3.2.3(1)]{Sheffield}; apply this to $f$, $g$ and $fg$.
\end{proof}

\subsection{The pair and the percolation}\label{subsec:pair}

Let $1<c\le\sqrt2$ and $u\in(0,1)^2\cap\Q^2$, and suppose that a smooth phase $\mu$ of slope $u$ exists. Let
$n\ge2$ and $\nu^{(t)}$ be as in Theorem~\ref{thm:structure}, fix $t$ in the coset, and put
\[
\nu_1:=\nu^{(t)},\qquad\nu_2:=\nu^{(t+1/n)} .
\]
Let $L_u:=\{v\in\Z^2:\ u\cdot v\in\Z\}$, a sublattice of full rank, since it contains $n\Z^2$. Then:
\begin{itemize}
\item[(P1)] $\nu_1,\nu_2$ are extremal Gibbs measures on heights; $\nu_1\lel\nu_2\lel\nu_1+1$;
$\nu_1\ne\nu_2$ and $\nu_2\ne\nu_1+1$, because their offsets $t$, $t+\frac1n$, $t+1$ are distinct.
\item[(P2)] For $v\in L_u$, $\theta_v\nu_i=\nu_i+u\cdot v$ by Theorem~\ref{thm:structure}. So $\nu_i$ is
invariant under $\psi\mapsto\theta_v\psi-u\cdot v$.
\item[(P3)] $\nu_i$-almost surely, $(h(\pm me_j)-h(0))/m\to\pm s_j$: this holds $\hat\mu$-almost surely by
Lemma~\ref{lem:growth}, and $\nu_i$ has mass $1/n$ in $\hat\mu$ up to an integer shift.
\end{itemize}
Let
\[
\PP:=\nu_1\otimes\nu_2\otimes\mathrm{Leb}^{\otimes\Diag},
\]
with $\mathrm{Leb}$ the uniform law on $(0,1)$: the law of $(\psi_1,\psi_2,U)$. The honest difference is
$D=\psi_2-\psi_1$. For $v\in L_u$ the map
$\Theta_v:(\psi_1,\psi_2,U)\mapsto(\theta_v\psi_1-u\cdot v,\ \theta_v\psi_2-u\cdot v,\ \theta_vU)$ preserves
$\PP$, and $D\circ\Theta_v=\theta_vD$, $\Gamma\circ\Theta_v=\theta_v\Gamma$.

\begin{lemma}[Both sides percolate]\label{lem:both}
$\PP$-almost surely $\Gamma$ has an infinite cluster and $\Gamma^c$ has an infinite cluster.
\end{lemma}

\begin{proof}
The triples $(\psi_1,\psi_2,n^0)$ and $(\psi_1,\psi_2,n^1)$ both have law $\nu_1\otimes\nu_2\otimes\pi$. If
$0\notin I^+$ for this law, Lemma~\ref{lem:domination} gives $\nu_2\lel\nu_1$, and with $\nu_1\lel\nu_2$ and
Lemma~\ref{lem:equalmeans}, $\nu_1=\nu_2$, contradicting (P1). So $(\psi_1,\psi_2,n^0)$ has an infinite
plus cluster at level $0$ almost surely, and by Lemma~\ref{lem:Gamma}(b) $\Gamma$ has an infinite cluster.
If $1\notin I^-$, Lemma~\ref{lem:domination} gives $\nu_1+1\lel\nu_2$, so $\nu_2=\nu_1+1$, again a
contradiction. So $(\psi_1,\psi_2,n^1)$ has an infinite minus cluster at level $1$ almost surely, and by
Lemma~\ref{lem:Gamma}(c), which is where $q\ge\frac12$ is used, $\Gamma^c$ has an infinite cluster.
\end{proof}

\begin{lemma}[Uniqueness]\label{lem:uniqueGamma}
$\PP$-almost surely $\Gamma$ has exactly one infinite cluster and $\Gamma^c$ has exactly one infinite
cluster.
\end{lemma}

The proof is a Burton--Keane argument with the merging step of Lemma~\ref{lem:unique}, adapted to the
site configuration; it does not use $q\ge\frac12$, and it is given in Section~\ref{subsec:BKGamma}.

\begin{lemma}[The bond configuration]\label{lem:bond}
Let $\omega\in\{0,1\}^{E(\Tri)}$ be given by $\omega_e=1$ if and only if both endpoints of $e$ are in $\Gamma$.
Under $\PP$:
\begin{enumerate}
\item[(a)] the law of $\omega$ is invariant under the translations of $\Tri$ by $L_u$;
\item[(b)] it satisfies the FKG inequality for all increasing events;
\item[(c)] almost surely $\omega$ has a unique infinite cluster, and the dual configuration $\omega^*$ on
the planar dual $\Tri^*$, $\omega^*_{e^*}=1-\omega_e$, has a unique infinite cluster.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\Gamma\circ\Theta_v=\theta_v\Gamma$, and $\PP$ is invariant under $\Theta_v$.

(b) By Lemma~\ref{lem:Gamma}(a), $\omega$ restricted to finitely many edges is a nondecreasing local
function of $X:=(\psi_2,-\psi_1,-U)$. Under $\PP$ the three components of $X$ are independent; $\psi_2$ is
positively associated by Lemma~\ref{lem:FKG}; $-\psi_1$ is positively associated, because
Lemma~\ref{lem:FKG} applied to nonincreasing functions of $\psi_1$ gives the same inequality; and the
product law of $-U$ is positively associated by Harris's inequality~\cite{Harris}. A product of positively
associated laws is positively associated, as one sees by integrating one coordinate at a time: the
partial integrals of bounded nondecreasing local functions are nondecreasing and local
\cite[Lemma~9.2.3]{Sheffield}. So increasing events of $\omega$ that depend on finitely many edges are
positively correlated. For general increasing Borel events $A,B\subset\{0,1\}^{E(\Tri)}$ and
$\varepsilon>0$, choose compact sets $K_A\subset A$, $K_B\subset B$ with mass at least that of $A$, $B$ minus
$\varepsilon$; their upward closures are closed, increasing and contained in $A$, $B$; and a closed
increasing set $K$ is the decreasing limit of the increasing local events
$K_m:=\{\omega:\text{some element of }K\text{ agrees with }\omega\text{ on the first }m\text{ edges}\}$. Passing
to the limits $m\to\infty$ and $\varepsilon\to0$ gives~(b).

(c) The clusters of $\omega$ with more than one vertex are the $\Gamma$-clusters with more than one vertex.
In $\Tri^*$, whose vertices are the triangles, the dual edges that cross the edges at a site $y\notin\Gamma$
are all open and form a cycle $C_y$ through the triangles containing $y$; every open dual edge lies on
such a cycle; $C_y$ and $C_{y'}$ share an edge when $y,y'\notin\Gamma$ are adjacent; and two open dual edges
at a common triangle cross edges of that triangle with endpoints $y,y'\notin\Gamma$ that are equal or
adjacent. So the clusters of $\omega^*$ that contain an edge correspond bijectively to the clusters of
$\Gamma^c$, infinite ones to infinite ones. Now use Lemma~\ref{lem:uniqueGamma}.
\end{proof}

\subsection{Proofs of Theorem~\ref*{thm:rational} and Corollary~\ref*{cor:all}}\label{subsec:proofrational}

The planar input is the non-coexistence theorem in the form of Duminil-Copin, Raoufi and Tassion
\cite[Theorem~1.5]{DRT}, who attribute it to Sheffield~\cite{Sheffield} (compare his Theorem~9.3.1):
\emph{there is no
translation-invariant measure on the bond configurations of a planar, locally finite, doubly periodic
graph that satisfies the FKG inequality for all increasing events and for which, almost surely, both
$\omega$ and $\omega^*$ have a unique infinite connected component.} A doubly periodic graph is an embedded
planar graph that is invariant under the action of a lattice isomorphic to $\Z\oplus\Z$, and invariance
of the measure is invariance under that lattice \cite[p.~4 and Section~4]{DRT}.

\begin{proof}[Proof of Theorem~\ref{thm:rational}]
Suppose that a smooth phase of slope $u$ exists. Then the law of $\omega$ under $\PP$ is a measure on the
bond configurations of the planar, locally finite graph $\Tri$, which is invariant under the lattice
$L_u\cong\Z\oplus\Z$; the measure is invariant under $L_u$, satisfies the FKG inequality, and almost surely
$\omega$ and $\omega^*$ each have a unique infinite cluster (Lemma~\ref{lem:bond}). This contradicts
\cite[Theorem~1.5]{DRT}. So every phase of slope $u$ is rough. By Theorem~\ref{thm:dichotomy}(ii) there is
at most one, and it is extremal; existence is Lemma~\ref{lem:existence}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:all}]
Theorems~\ref{thm:irrational} and~\ref{thm:rational}; the statement at $u=(\frac12,\frac12)$ for $1<c\le2$ is
\cite[Theorem~1.2]{P26}.
\end{proof}

\begin{remark}[Where $c\le\sqrt2$ is used, and why the construction stops there]\label{rem:obstruction}
The bound $c\le\sqrt2$ is used only in Lemma~\ref{lem:Gamma}(c). At a checkerboard block, with $D=1$ on
$d$ and $D=0$ on $d^\perp$, both height functions have a vertex of weight $c$. Cutting $d$ at level $0$,
that is, swapping one face of $d$, and cutting $d^\perp$ at level $1$ each turn both vertices into
vertices of weight $1$, so the weight of the pair drops from $c^2$ to $1$. In any scheme in which swaps
are weight-preserving involutions with auxiliary randomness attached to the block, the conditional
probability that a given one of the two cuts is allowed is therefore at most $c^{-2}=q$: the swap maps
the allowed part of the checkerboard state, preserving the weight, into the cut state, whose weight is
$c^{-2}$ times that of the checkerboard state. It equals $q$ when the cut state can always be swapped
back, as for the swaps of \cite{P26}. Planar non-crossing requires that at least one of the two cuts is
always allowed, hence $2q\ge1$. This is the obstruction for this construction, not a statement about
the model. For $\sqrt2<c\le2$, that is $-1\le\Delta<0$, the two bridges are both open with probability at
least $1-2q>0$ whatever the coupling, the clusters $T_0^+$ and $T_1^-$ may cross, and neither
\cite[Theorem~1.5]{DRT} nor \cite[Theorem~9.3.1]{Sheffield} applies. What would reopen the route in that
range is an input that distinguishes $c\le2$ from $c>2$ for pairs of configurations at a general slope;
an input of this kind is needed by any argument that also covers the slope $(\frac12,\frac12)$, since for
$c>2$ a smooth phase exists there (Section~\ref{sec:limits}). We do not know one.
\end{remark}

\begin{remark}[Irrational slopes]\label{rem:irrationalplanar}
Lemmas~\ref{lem:Gamma} and~\ref{lem:FKG} do not use rationality, but (P2) does: at a slope with an
irrational coordinate, the translations $v$ with $u\cdot v\in\Z$ do not form a lattice of full rank.
Sheffield treats this case with a set that is empty on half of the probability space and whose
boundary path has an invariant law \cite[Section~9.3]{Sheffield}. This needs his Theorem~9.3.1 rather
than the form of \cite{DRT}, and an embedding of $\Tri$ in $\Z^2$ that keeps both $\Gamma$ and its
complement NN-connected. We have not carried this out; roughness at irrational slopes is not proved
here for any $c>1$.
\end{remark}

\subsection{Uniqueness of the infinite clusters}\label{subsec:BKGamma}

\begin{proof}[Proof of Lemma~\ref{lem:uniqueGamma}]
$\PP$ is trivial on the tail $\sigma$-field of $(\psi_1,\psi_2,U)$, as in the proof of
Lemma~\ref{lem:domination}, and every event that is invariant under all $\Theta_v$, $v\in L_u$, is almost
surely equal to a tail event, by the argument of Lemma~\ref{lem:ergcomp} with the measure-preserving maps
$\Theta_v$ (Appendix~\ref{app:standard}). So the numbers $N$ and $N^c$ of infinite clusters of $\Gamma$ and
of $\Gamma^c$ are almost surely constant, and they are at least $1$ by Lemma~\ref{lem:both}.

\emph{The clusters of $\Gamma$.} We use the modification of the proof of Lemma~\ref{lem:unique}. For an
integer $j\ge2$ and $r\le r'$, let $\cA$ be the event that $\Lambda_r$ contains faces of $j$ distinct infinite
$\Gamma$-clusters and that $G\le h_2$ off $\Lambda_{r'}$, where $A_0$ is the smallest even integer at least
$\max_{\Lambda_r}h_1+2r+2$, $G(x):=A_0-|x|_1$ and $S_G:=\{G\ge h_1+2\}\supset\Lambda_r$; if $\Gamma$ has at
least $j$ infinite clusters, $\cA$ has positive probability for suitable $r\le r'$, by (P3) and
Lemma~\ref{lem:cone}. On $\cA$ replace $h_2$ by $h_2\vee(G\wedge(h_1+2))$. This changes $\psi_2$ on faces
of $\Lambda_{r'}$ only, and since $\nu_2$ is a Gibbs measure the modified configuration has positive
conditional probability given $(\psi_1,U)$ and $\psi_2$ off $\Lambda_{r'}$. The new difference is
$D''=\max(D,\min((G-h_1)/2,1))\ge D$, so $\Gamma'':=\Gamma(D'',U)\supset\Gamma$ by Lemma~\ref{lem:Gamma}(a).
The faces of $\Gamma''\setminus\Gamma$ have $D''\ge1>D$ and therefore lie in $S_G\cap\Lambda_{r'}$; this set is
NN-connected, contains $\Lambda_r$, and is contained in $\Gamma''$. Membership of a block centre depends on
$D$ only through the pattern $\ind{D\ge1}$ on its block, so a centre of $\Gamma''\setminus\Gamma$ is adjacent
to a face of $S_G\cap\Lambda_{r'}$. Let $\hat Q$ be the union of $S_G\cap\Lambda_{r'}$ and of the centres of
$\Gamma''$ adjacent to it: a finite connected subset of $\Gamma''$ that contains $\Gamma''\setminus\Gamma$ and
meets every $\Gamma$-cluster that has a face in $\Lambda_r$. Hence the infinite $\Gamma$-clusters that meet
$\Lambda_r$ are merged in $\Gamma''$, no cluster is split, because $\Gamma\subset\Gamma''$, and every infinite
$\Gamma''$-cluster contains, outside the finite set $\hat Q$, an infinite connected subset of $\Gamma$.

If $2\le N<\infty$, take $j=N$: with positive probability the modified configuration has one infinite
cluster, a contradiction. If $N=\infty$, take $j=3$: with positive probability $\hat Q$ is a finite
connected set whose removal leaves at least three infinite components, and the counting argument of
Burton and Keane~\cite{BurtonKeane} applies as in \cite[Lemma~4.12]{P26}, with the tiles
$\Lambda_{r'}+Kz$, $z\in\Z^2$, where $K$ is a multiple of the order $n$ of $G_u$ and $K\ge2r'+2$. Since $K$ is
a multiple of $n$, $K\Z^2\subset L_u$, so the tiles are translates of one another by elements of $L_u$
and carry the translated events with the same probability, $\Theta_v$ preserving $\PP$. The bound
$K\ge2r'+2$ makes the sets $\hat Q$ of distinct tiles disjoint, which the counting needs: the faces of
the set $\hat Q$ of the tile $\Lambda_{r'}+Kz$ lie in that tile, and its block centres are corners of
faces of that tile, hence lie in the square $[-r'-\frac12,r'+\frac12]^2+Kz$; these squares are disjoint
for distinct $z$ exactly when $K\ge2r'+2$. (With $K=2r'+1$, a block with two faces in each of two
adjacent tiles has a centre that can belong to the sets $\hat Q$ of both.)

\emph{The clusters of $\Gamma^c$.} The same argument applies with the two copies exchanged and the
threshold moved. On the corresponding event replace $h_1$ by $h_1\vee(G\wedge h_2)$, with $A_0$ now the
smallest even integer at least $\max_{\Lambda_r}h_2+2r$, and $G\le h_1$ off $\Lambda_{r'}$. Since $A_0$ is
even, $G(x)=A_0-|x|_1\equiv x_1+x_2\pmod2$, the parity of a height in $h$-coordinates, so $G$ is an
admissible height, and $G\wedge h_2$ and $h_1\vee(G\wedge h_2)$ are admissible by (S1). Then
$D''=\min(D,\max((h_2-G)/2,0))\le D$ and $\Gamma''\subset\Gamma$; the faces of $\Gamma\setminus\Gamma''$ have
$D\ge1>0\ge D''$ and lie in the NN-connected set $\{G\ge h_2\}\cap\Lambda_{r'}\subset(\Gamma'')^c$; and the
centres of $\Gamma\setminus\Gamma''$ are adjacent to it. The argument is then identical for the clusters of
the complement, with the same tiles.
\end{proof}

\section{What is not covered}\label{sec:limits}

\subsection{Open cases}

\begin{enumerate}
\item[(1)] \emph{Rational slopes for $c>\sqrt2$.} For every $c>\sqrt2$ and rational $u\ne(\frac12,\frac12)$,
neither uniqueness nor roughness is proved. By
Theorem~\ref{thm:structure} the question is reduced to this: can a smooth phase of slope $u$ exist, and
if so, is its class $t_\mu$ determined? The construction of Section~\ref{sec:planar} cannot answer it, for
the reason given in Remark~\ref{rem:obstruction}.
\item[(2)] \emph{Roughness and extremality at irrational slopes}, for every $c>1$; this would be the
analogue of \cite[Corollary~9.1.2]{Sheffield}. For $c\le\sqrt2$ a possible route is described in
Remark~\ref{rem:irrationalplanar}; for $c>\sqrt2$ the difficulty is that of item~(1).
\item[(3)] \emph{The slope $(\frac12,\frac12)$ for $c>2$.} Roughness fails there (Remark~\ref{rem:GP}).
Uniqueness of the phase with respect to the full group $\Z^2$ is not addressed in this paper.
\item[(4)] \emph{The components at irrational slopes.} The decomposition of a smooth phase of irrational
slope into a monotone family of extremal measures indexed by the offset
\cite[Theorem~8.7.8]{Sheffield} is not developed; Theorem~\ref{thm:irrational} does not need it.
\item[(5)] \emph{Other weights and groups.} The case $c=1$ is covered by
\cite[Theorem~9.1.1]{Sheffield} and is excluded here because the swaps need $q<1$. The case $a\ne b$ is
not treated. For the parity-preserving sublattice of translations the proofs are not written out
(Section~\ref{subsec:lattices}).
\item[(6)] \emph{Existence.} The existence of a phase at every interior slope
(Lemma~\ref{lem:existence}) is assembled from the cited theorems of Sheffield and of Lammers and
Tassy~\cite{LammersTassy}, which we do not reprove.
\end{enumerate}

\begin{remark}[The slope $(\frac12,\frac12)$ for $c>2$]\label{rem:GP}
For $c>2$, Glazman and Peled prove that the height function is localised: there are extremal Gibbs
measures on heights that are invariant under the parity-preserving translations
\cite[Theorem~2]{GlazmanPeled}. Let $\nu$ be one of them, written in the variable $\psi$, so that
$\theta_v\nu=\nu+\frac12(v_1+v_2)$ for $v_1+v_2$ even. Then $\frac12(\grad(\nu)+\grad(\theta_{e_1}\nu))$ is a
gradient Gibbs measure, invariant under $\Z^2$. It is ergodic: $\grad(\nu)$ is invariant under
$L_{\mathrm{ev}}$ and trivial on the tail $\sigma$-field, and by the argument of
Appendix~\ref{app:standard} an event invariant under $L_{\mathrm{ev}}$ is $\grad(\nu)$-almost surely equal
to a tail event; so an event invariant under $\Z^2$ has probability $0$ or $1$ under $\grad(\nu)$, and the
same probability under $\grad(\theta_{e_1}\nu)$. It is smooth, being the gradient law of
$\frac12(\nu+\theta_{e_1}\nu)$; and its slope is
$(\frac12,\frac12)$, because the heights are integrable (Lemma~\ref{lem:logconcave}) and their law is
invariant under the parity-preserving translations. So for $c>2$ there is a smooth phase of slope
$(\frac12,\frac12)$ with respect to $\Z^2$, a slope outside the dual lattice $\Z^2$. This is consistent with
Theorems~\ref{thm:levels}, \ref{thm:dichotomy} and~\ref{thm:structure}, which give $n=2$ and a spectrum of
two points at distance $\frac12$; Theorem~\ref{thm:irrational} does not apply, the slope being rational;
and Theorem~\ref{thm:rational} does not apply, since Lemma~\ref{lem:Gamma}(c) needs $q\ge\frac12$. With
respect to the parity-preserving sublattice there are two distinct smooth phases of this slope
\cite[Theorem~2]{GlazmanPeled} (and, for large $c$ and the sublattice $2\Z^2$, \cite[Section~8.8]{Sheffield}),
which is one reason why we state every result for the group $\Z^2$.
\end{remark}

\subsection{Where the hypotheses are used}

\emph{$c>1$ and $c\ge1$.} For $c<1$ one has $q=c^{-2}>1$: $\pi_0$ is not a probability law and separating
a saddle gains weight, so the swaps of \cite{P26} fail; moreover the diagonal potential is then
concave, so the convexity behind Lemma~\ref{lem:FKG} is lost; for $c<1$ the FKG property fails
\cite[p.~9]{DKMO}. The inequality $c>1$ is used in every swap, and $c\ge1$ in the FKG inequality and in
the strict convexity behind Lemma~\ref{lem:existence}.

\emph{Phases of one slope.} In the proof of Theorem~\ref{thm:levels}, that $\mu_1,\mu_2$ are phases of the
same slope $u$ is used in Lemma~\ref{lem:tilt}, which makes their product an optimiser of the tilted
pressure of pairs with one $\lambda$ for both, so that the image of a weight-preserving map is a Gibbs
measure. Ergodicity is used in Lemma~\ref{lem:growth} and in the identification of the marginals of the
conditioned measure $\kappa$.

\emph{Interior slopes.} At a slope on the boundary of $[0,1]^2$ the supergradient $\lambda$ of
Lemma~\ref{lem:tilt} may not exist, and Lemma~\ref{lem:cone} fails because $|s_j|=1$ for some $j$. In the
proof of Theorem~\ref{thm:levels} these are the two places where the slope has to be interior.

\emph{Planarity.} Theorems~\ref{thm:levels}, \ref{thm:dichotomy}, \ref{thm:irrational}
and~\ref{thm:structure} use no planarity, and they do not constrain the class $t_\mu$.
Theorem~\ref{thm:rational} uses planarity twice: in the triangulation of Lemma~\ref{lem:Gamma} and in
\cite[Theorem~1.5]{DRT}.

\emph{Slopes outside the dual lattice.} The proof of Theorem~\ref{thm:rational} starts from two different
extremal components $\nu^{(t)}\lel\nu^{(t+1/n)}\lel\nu^{(t)}+1$, which exist because $n\ge2$. For the
six-vertex model with the translations of $\Z^2$ this is automatic, since no interior slope lies in the
dual lattice. At a slope in the dual lattice of a model one has $n=1$, the pair does not exist, and
Lemma~\ref{lem:both} fails. This is as it must be: nearest-neighbour models can have smooth phases at
such slopes (see the discussion after \cite[Corollary~9.1.2]{Sheffield}).

\emph{Rough phases.} For a rough phase $\mu$ of an interior slope, Corollary~\ref{cor:fourcases} shows
that the difference of two independent samples of $\mu$, with independent residual energies, almost
surely has no infinite FK cluster at any level. For $1<c\le2$ this applies to the plane measure of
\cite{DKLM}, by \cite[Theorem~1.5]{P26}.

\appendix
\section{Free energy with a tilt: proofs of Lemmas~\ref*{lem:FEbook} and~\ref*{lem:FEmap}}\label{app:FE}

The proofs follow \cite[Section~4.5]{P26}. We write out the bookkeeping, and for the steps that are
taken from \cite{P26} we state what changes. The notation is that of Section~\ref{subsec:FE}; $H$ denotes
Shannon entropy, $\cH(\cdot\,\|\,\cdot)$ relative entropy, $N_\Lambda$ the number of diagonals $d\subset\Lambda$, and
$\pi_\Lambda$ the product of $\pi_0$ over these diagonals.

\begin{proof}[Proof of Lemma~\ref{lem:FEbook}]
(a) As in \cite[Lemma~4.6(ii)]{P26}: the Shannon entropy of the decorated pattern on $\Lambda$ is at most
that of the two gradient patterns plus $o(|\Lambda|)$, so $\sfh(Q)\le\sfh(Q^1)+\sfh(Q^2)$, and
\[
\sfh(Q^i)+\log c\cdot Q^i\bigl(\sa(\psi;d^+_0)+\sa(\psi;d^-_0)\bigr)-\lambda\cdot S(Q^i)=P_\lambda(Q^i)+\log c\le P^*_\lambda+\log c
\]
by Lemma~\ref{lem:tilt}.

(b) Write $\tilde Q^{\pr}$ for the pair marginal of $\tilde Q$ and $\tilde Q_\Lambda$, $\tilde Q^{\pr}_\Lambda$ for
the laws of the patterns on $\Lambda$. Since $W_\Lambda=c^{\sum_{d\subset\Lambda}(\sa(\psi_1;d)+\sa(\psi_2;d))}\prod_{d\subset\Lambda}q^{n_d}$ and
$\pi_\Lambda(n)=(1-q)^{N_\Lambda}\prod_{d\subset\Lambda}q^{n_d}$, the chain rule for relative entropy gives
\begin{equation}\label{eq:chain}
\begin{aligned}
\FE^\lambda={}&\Bigl[-H(\text{pair pattern})-\log c\cdot\tilde Q\Bigl(\sum_{d\subset\Lambda}\bigl(\sa(\psi_1;d)+\sa(\psi_2;d)\bigr)\Bigr)
+\lambda\cdot\tilde Q(J_\Lambda)\Bigr]\\
&+\cH\bigl(\tilde Q_\Lambda\,\big\|\,\tilde Q^{\pr}_\Lambda\otimes\pi_\Lambda\bigr)+N_\Lambda\log(1-q).
\end{aligned}
\end{equation}
The relative entropy is nonnegative, $N_\Lambda/|\Lambda|\to2$, and the bracket divided by $|\Lambda|$ tends to
$-P^{(2)}_\lambda(\tilde Q^{\pr})\ge-(2P^*_\lambda+2\log c)$ by~(a); the number of NN pairs in $\Lambda$ in each
direction is $|\Lambda|(1+o(1))$.

(c) Under $\mub$ the three components are independent, so the relative entropy in \eqref{eq:chain}
vanishes, and the bracket divided by $|\Lambda|$ tends to
$-\sum_i(P_\lambda(\mu_i)+\log c)=-(2P^*_\lambda+2\log c)$ by Lemma~\ref{lem:tilt}.

(d) Let $\varepsilon:=\mub(\Ebar)$. If $\varepsilon=1$ this is~(c). Otherwise $\kappa^c:=\mub(\cdot\mid\Ebar^c)$
is translation-invariant and $\mub=\varepsilon\kappa+(1-\varepsilon)\kappa^c$. The quantity $\FE^\lambda$ is the
relative entropy with respect to the finite measure $\mathcal R_\Lambda:=W^\lambda_\Lambda\times{}$counting
measure on the countable set of patterns. Pointwise $\mub_\Lambda(z)\ge\varepsilon\kappa_\Lambda(z)$ and
$\mub_\Lambda(z)\ge(1-\varepsilon)\kappa^c_\Lambda(z)$, hence
\[
\cH(\mub_\Lambda\,\|\,\mathcal R_\Lambda)\ \ge\ \varepsilon\,\cH(\kappa_\Lambda\,\|\,\mathcal R_\Lambda)
+(1-\varepsilon)\,\cH(\kappa^c_\Lambda\,\|\,\mathcal R_\Lambda)+\varepsilon\log\varepsilon+(1-\varepsilon)\log(1-\varepsilon).
\]
Divide by $|\Lambda|$, and use~(c) on the left and~(b) for $\kappa^c$:
$\varepsilon\cdot\limsup_\Lambda|\Lambda|^{-1}\cH(\kappa_\Lambda\,\|\,\mathcal R_\Lambda)\le F^*-(1-\varepsilon)F^*$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:FEmap}]
\emph{Step 1: the map costs at most the entropy of $B_\Lambda$.} By (G3), $W^\lambda_\Lambda$ is the same
function of $(X_\Lambda,B_\Lambda)$ and of $(Y_\Lambda,B_\Lambda)$, since $J_\Lambda$ depends only on the gradients
of $\psi_1+\psi_2$. As in \cite[Lemma~4.5]{P26}, the bijection between the two gives
\[
\FE^\lambda(Y_\Lambda)\le\FE^\lambda(X_\Lambda)+\log\#\{\text{values of }B_\Lambda\}=\FE^\lambda(X_\Lambda)+o(|\Lambda|).
\]

\emph{Step 2: the source.} Adding a decoration to a pattern lowers $\FE^\lambda$: it subtracts a
conditional entropy and does not change $W^\lambda_\Lambda$. So by Lemma~\ref{lem:FEbook}(d),
$\limsup_\Lambda|\Lambda|^{-1}\FE^\lambda(X_\Lambda)\le F^*$.

\emph{Step 3: the image is optimal.} Let $Y^{\pr}$ be the pair part of $Y$, that is, the gradients and
the decoration field, and $\rho^{\pr}$ its law. The identity \eqref{eq:chain} holds for $Y_\Lambda$, with the
pattern of $Y^{\pr}$ in place of the pair pattern. With Steps~1 and~2, and Lemma~\ref{lem:FEbook}(a) for
$\rho^{\pr}$, it gives
\[
P^{(2)}_\lambda(\rho^{\pr})=2P^*_\lambda+2\log c\qquad\text{and}\qquad
\lim_\Lambda\frac1{|\Lambda|}\,\cH\bigl(\law Y_\Lambda\,\big\|\,\law Y^{\pr}_\Lambda\otimes\pi_\Lambda\bigr)=0 .
\]
This is \cite[Proposition~4.7]{P26} with $P^*$ replaced by $P^*_\lambda$; the term
$\lambda\cdot\rhob(J_\Lambda)/|\Lambda|$ converges to $\lambda\cdot(S(\rho^1)+S(\rho^2))$ by translation invariance,
where $\rho^1,\rho^2$ are the gradient marginals of $\rhob$.

\emph{Step 4: the residual energies.} The proof of \cite[Lemma~4.8]{P26} applies word for word: it uses
the second statement of Step~3, the translation invariance of $\rhob$, and the last clause of (G2). So
under $\rhob$ the field $n'$ is independent and identically distributed with law $\pi_0$, and independent
of the pair $(\psi_1',\psi_2')\in\Om$.

\emph{Step 5: the pair is a Gibbs measure.} This is \cite[Lemma~4.9]{P26} with a tilt. Fix $N\ge3$, and
let $\mathbb Y_N$ be the nearest-neighbour subshift of finite type of pairs reduced modulo $N$ and
$\rho_N$ the law of the pair of $\rhob$ reduced modulo $N$ after a uniform common shift, as there. Let
$\Phi$ be the interaction of \cite[Lemma~4.9]{P26}, which assigns $-\log w_x(y_1)-\log w_x(y_2)$ to the block
$B(x)$, and add for every NN pair $\{x,x+e_j\}$ the term
\[
\Phi^\lambda_{\{x,x+e_j\}}(y):=\lambda_j\cdot(\delta_1+\delta_2),
\]
where $\delta_i\in\{0,1\}$ is the increment $y_i(x+e_j)-y_i(x)$ modulo $N$. The sum $\Phi+\Phi^\lambda$ is
bounded, of finite range and translation-invariant, hence absolutely summable. For an interaction $\Psi$
let $f_\Psi:=\sum_{A\ni0}\Psi_A/|A|$ be its energy observable \cite[Section~2.2]{BGMT}, as in
\cite[Lemma~4.9]{P26}. For a translation-invariant measure $Q$ on $\mathbb Y_N$ with gradient marginals
$Q^1,Q^2$,
\[
\sfh(Q)-Q(f_{\Phi+\Phi^\lambda})=\sfh(Q)+\sum_iQ^i(\log w_0)-\lambda\cdot\bigl(S(Q^1)+S(Q^2)\bigr)\le2P^*_\lambda
\]
by Lemma~\ref{lem:FEbook}(a), and $\rho_N$ attains $2P^*_\lambda$ by Step~3; the entropies of $\rho_N$ and of
$\rho^{\pr}$ both equal the entropy of the gradient pair, as in \cite{P26}. So $\rho_N$ is an equilibrium
measure for $f_{\Phi+\Phi^\lambda}$, and by the Lanford--Ruelle theorem for subshifts of finite type
\cite[Theorem~1.1(b)]{BGMT} it is a Gibbs measure for $\Phi+\Phi^\lambda$.

Let $A$ be a box and fix the configuration off $A$. The patterns on $A$ that are compatible with it
correspond to the admissible fillings of $A$ for each copy, as in \cite{P26}, the complement of $A$
being connected. For such a filling, the sum over the NN pairs $\{x,x+e_j\}$ that meet $A$ of the
increment of $\psi_i$ telescopes along each line: it equals the sum, over the maximal segments of $A$ in
the direction $e_j$, of $\psi_i$ at the first face after the segment minus $\psi_i$ at the last face
before it, and this is fixed by the exterior. So $\Phi^\lambda$ contributes a constant factor, and the
conditional law on $A$ is $\gamma_A\otimes\gamma_A$. The passage from the heights modulo $N$ to the honest
difference, and from boxes to general finite sets, is as in \cite[Lemma~4.9]{P26}. Together with Step~4
this gives $\rhob\gb_\Lambda=\rhob$ for every finite $\Lambda$.
\end{proof}

\section{The fold at an interior slope: proof of Proposition~\ref*{prop:fold}}\label{app:fold}

The notation is that of Section~\ref{subsec:fold}. Section~\ref{app:foldmain} runs the argument of
\cite[Section~4]{P26} at slope $u$, and Section~\ref{app:robust} treats finite modifications of the
residual energies.

\subsection{The argument of the zero-slope paper at slope \texorpdfstring{$u$}{u}}\label{app:foldmain}

\begin{proof}[Proof of Proposition~\ref{prop:fold}]
We run \cite[Section~4]{P26} with $\kappa:=\mub(\cdot\mid\EZZ)$ in place of $\mub$. The event $\EZZ$ is
robust by (S6), so $\kappa$ is invariant under translations and under every $\gb_\Lambda$, and its two
gradient marginals are $\mu_1$ and $\mu_2$: the density of each marginal is a translation-invariant
function, hence constant by ergodicity. Let $\Psh$ be the law on $\cS:=\Om/\langle V_{2M}\rangle$ of the
class of the lift with $D(0)=\vartheta$, where the gradient triple has law $\kappa$ and $\vartheta$ is
uniform on $\{0,\dots,2M-1\}$ and independent, and let $\rhob:=\Psh\circ R^{-1}$.

\emph{The image is a Gibbs measure.} The band index, the fold and
\cite[Lemmas~4.1--4.4]{P26} are statements about single triples with $I^-=\Z$ and are unchanged.
Lemma~\ref{lem:FEmap} applies with $X_\Lambda,Y_\Lambda,B_\Lambda$ as in \cite[Section~4.4]{P26}: there
$X_\Lambda$ is the triple pattern with the decoration $D\bmod2M$, $Y_\Lambda$ is the pattern of the image
with the decorations $D'\bmod2M$ and $\max(-1,\min(M+1,D'))$, and $B_\Lambda$ records the band index on
the boundary of $\Lambda$ relative to a corner and two further bounded variables. Conditions (G1)--(G3)
are the reconstruction lemma \cite[Lemma~4.4]{P26}, together with \cite[Lemma~4.2(i),(iii)]{P26} and the
counts of values made in \cite[Section~4]{P26}. Hence $\rhob$ is translation-invariant and
$\rhob\gb_\Lambda=\rhob$ for every finite $\Lambda$, which is \cite[Proposition~4.10]{P26} at slope $u$.

\emph{Finitely many infinite clusters.} Write $h_i=2\psi_i-x_1-x_2$ and $h_i'=2\psi_i'-x_1-x_2$ for the
heights of the original and of the image. By Lemma~\ref{lem:growth}, $\Psh$-almost surely
$(h_i(\pm me_j)-h_i(0))/m\to\pm s_j$ and $D'(\pm me_j)/m\to0$, so the increments of
$h_1'=(h_1+h_2)/2-D'$ and of $h_2'=(h_1+h_2)/2+D'$ have the same limits. Lemma~\ref{lem:cone} then gives
the finiteness of $\{x:h_2'(x)+|x|_1<A\}$ for every $A$, which is the only consequence of
\cite[Lemma~4.11]{P26} that the modification step in the proof of \cite[Lemma~4.12]{P26} uses; the rest
of that proof is unchanged, and the mirror case uses $h_1'$. So $\rhob$-almost surely the plus graph at
level $0$ and the minus graph at level $M$ of the image have finitely many infinite clusters, and
$\cM,\cM'$ are almost surely finite.

\emph{The two cases.} The final argument of the proof of \cite[Theorem~1.4]{P26} applies as written. Its
Case~2, in which $\cM=\emptyset=\cM'$ almost surely, is impossible by the argument given there, which
uses only \cite[Lemma~4.3(a)]{P26} and the invariance of $\rhob$ under the kernels $\gb_\Lambda$: the image
would be invariant under the exchanges at the levels $0$ and $M$, so that $D'(0)$ would have the law of
$D'(0)+2M$. In its Case~1 the event $\Ebar_0$ and the lift $\fd$ described after
Proposition~\ref{prop:fold} are defined, and $\mub(\Ebar_0)>0$. The translation invariance of $\Ebar_0$
and the commutation of $\fd$ with translations come from the translation covariance of $k$ and $R$. The
invariance of $\Ebar_0$ and the covariance of $\fd$ under a finite modification of $\psi_2$, or of
$\psi_1$, are verified in Case~1 of that proof.

\emph{Modifications of $n$, and simultaneous modifications.} The proof in \cite{P26} needed only
modifications of one height function, because it ended with (S9). Here the proposition is used in
Section~\ref{sec:swap} with the kernels $\gb_\Lambda$, which resample $\psi_1$, $\psi_2$ and $n$ at once. That
$\Ebar_0$ is invariant and $\fd$ unchanged under finite modifications of $n$ is proved in
Section~\ref{app:robust}: a diagonal is a saddle at one level at most, so only finitely many levels are
affected, at each of them the band structure changes on finitely many faces, and the sets $\cM$ and
$\cM'$ do not change. A simultaneous modification is the composition of three single ones,
\[
(\psi_1,\psi_2,n)\to(\tilde\psi_1,\psi_2,n)\to(\tilde\psi_1,\tilde\psi_2,n)\to(\tilde\psi_1,\tilde\psi_2,\tilde n),
\]
and each intermediate is a triple, since no condition links the three components. Each step is a
finite modification of a single component of a triple whose gradient triple is in $\Ebar_0$; so the
next one is in $\Ebar_0$ as well, and $\fd$ changes by $-(\tilde\psi_1-\psi_1)$, then by
$\tilde\psi_2-\psi_2$, then by $0$.
\end{proof}

\subsection{Finite modifications of the residual energies}\label{app:robust}

This section completes the proof of Proposition~\ref{prop:fold}: the event $\Ebar_0$ is invariant, and
the lift $\fd$ unchanged, under finite modifications of $n$.

Let $\om=(\psi_1,\psi_2,n)$ have its gradient triple in $\Ebar_0$, let $\tilde n\in\Z_{\ge0}^{\Diag}$ differ from
$n$ exactly on a finite set $\mathfrak F$ of diagonals, and put $\tilde\om:=(\psi_1,\psi_2,\tilde n)$. The two
triples have the same $\psi_1,\psi_2$, hence the same honest lifts $D$ and the same $2M$ classes of lifts
modulo $V_{2M}$; fix one lift $D$ and use it for both. By (S6), $\tilde\om$ has the same $I^+$ and $I^-$, so
it lies in $\EZZ$ and its band index $\tilde k$ is defined. Write $T_j,k,R$ for the objects of $\om$ and
$\tilde T_j,\tilde k$ for those of $\tilde\om$.

\emph{(1) Only finitely many levels are affected.} The vertex set $\{D\ne\ell\}$ and the NN edges of
$G_\ell$ depend on $D$ only, and a diagonal $d$ is an $\ell$-saddle only if $D=\ell$ on $d^\perp$. So $d$ is
an $\ell$-saddle for at most one $\ell$, the common value of $D$ on $d^\perp$ if $D$ is constant there, and
$n_d$ enters $G_\ell$ only at that level. Hence $G_\ell(\tilde\om)=G_\ell(\om)$ for every $\ell$ outside the
finite set $L_{\mathfrak F}:=\{D(z):\ z\in d^\perp,\ d\in\mathfrak F\}$, and $\tilde T_j=T_j$ whenever
$jM\notin L_{\mathfrak F}$.

\emph{(2) At each remaining level, $T_j$ changes by finitely many faces.} Let $S$ be the union of the
blocks of the diagonals in $\mathfrak F$, a finite set of faces, and $\partial S$ the finite set of faces
outside $S$ that are $*$-adjacent to $S$. An edge of $G_{jM}(\om)$ between two faces outside $S$ is an
edge of $G_{jM}(\tilde\om)$: for an NN edge because $D$ is unchanged; for a bridge $d$ because the block
of $d$ has a face outside $S$, so $d\notin\mathfrak F$ and $\tilde n_d=n_d$, while $D$ is unchanged. Let
$C$ be an infinite minus cluster of $G_{jM}(\om)$. If $C$ does not meet $S$, its faces and edges are
minus faces and edges of $G_{jM}(\tilde\om)$, so $C\subset\tilde T_j$. If $C$ meets $S$, every component of
$C\setminus S$ in $G_{jM}(\om)$ contains a face of $\partial S$, because $C$ is connected and the edges of
$G_{jM}$ join $*$-adjacent faces. So $C\setminus S$ has finitely many components, at least one of them
infinite, and each infinite one consists of minus faces joined by edges of $G_{jM}(\tilde\om)$, hence
lies in $\tilde T_j$. So a face of $T_j\setminus\tilde T_j$ lies in $S$ or in a finite component of
$C\setminus S$, for some infinite cluster $C$ that meets $S$, and that component contains a face of
$\partial S$. Such components are pairwise disjoint, so there are at most $|\partial S|$ of them, and
$T_j\setminus\tilde T_j$ is finite. The two triples differ in the same way, so $\tilde T_j\setminus T_j$ is
finite as well.

\emph{(3) $k$ and the image change on finitely many faces and diagonals.} Since
$k(x)=\min\{j:x\in T_{j+1}\}$, $k(x)$ differs from $\tilde k(x)$ only if $x\in T_j\triangle\tilde T_j$ for some
$j$; so by (1) and (2), $\tilde k=k$ off a finite set $F_k$ of faces. The image has
$(\psi_1',\psi_2')(x)=g_{k(x)}(\psi_1(x),\psi_2(x))$, and $n'_d$ is a function of $n_d$ and of
$\psi_1,\psi_2,\psi_1',\psi_2'$ on the two faces of $d$. So $R(\tilde\om)$ and $R(\om)$ differ only at faces
of $F_k$ and at diagonals that lie in $\mathfrak F$ or have a face in $F_k$.

\emph{(4) $\cM$ and $\cM'$ are unchanged.} Let $S'$ be the union of the blocks that contain a face of
$F_k$ or a diagonal of $\mathfrak F$, a finite set of faces. Then $k=\tilde k$ off $S'$, since
$F_k\subset S'$. A block with a face outside $S'$ is not among the blocks that form $S'$, so it contains
no face of $F_k$ and no diagonal of $\mathfrak F$; hence, by (3), it contains no face and no diagonal at
which the two images differ. Let $C'$ be an infinite plus FK cluster at level $0$ of $R(\om)$; by
\cite[Lemma~4.3(b)]{P26} it lies in one double band $\Pi_m$, computed with $k$. As in (2) and in the
proof of \cite[Lemma~3.10]{P26}, $C'\setminus S'$ has an infinite component $K'$, and the faces of $K'$
and the edges of $C'$ between them are faces and edges of the plus graph at level $0$ of $R(\tilde\om)$:
outside $S'$ the two images agree on faces, and every bridge between faces outside $S'$ lies in a block
on which they agree, diagonals included. So $K'$ lies in an infinite plus cluster $\tilde C'$ of
$R(\tilde\om)$, which by \cite[Lemma~4.3(b)]{P26} for $\tilde\om$ lies in one double band
$\tilde\Pi_{\tilde m}$, computed with $\tilde k$. Since $\tilde k=k$ on $K'$ and $K'\subset\Pi_m$, also
$K'\subset\tilde\Pi_m$, so $\tilde m=m$. Hence $\cM(\om;D)\subset\cM(\tilde\om;D)$, and exchanging the two
triples gives equality. The same argument at level $M$, with infinite minus clusters and the double
bands $\Pi'_m$, gives $\cM'(\om;D)=\cM'(\tilde\om;D)$. This holds for every lift $D$.

\emph{(5) Conclusion.} The sets $\cM(\cdot\,;D)$ and $\cM'(\cdot\,;D)$ are the same for $\om$ and
$\tilde\om$, for every lift $D$, and $\tilde\om\in\EZZ$; so the gradient triple of $\tilde\om$ is in
$\Ebar_0$. The lift $\fd$ is the smallest of the lifts $D$, one for each class, with $\min\cM(\cdot\,;D)=0$
(respectively $\min\cM'(\cdot\,;D)=0$), so it is the same function for $\om$ and $\tilde\om$. \qed

\section{Two standard arguments}\label{app:standard}

\subsection{Ergodic components are Gibbs}

\begin{proof}[Proof of Lemma~\ref{lem:ergcomp}]
$\Om$ is a Borel subset of the Polish space $(\{0,1\}^2)^F\times\Z^F\times\Z_{\ge0}^{\Diag}$, with the
coordinates $\nabla\psi_1$, $D$ and $n$, so $Q$ has an ergodic decomposition $Q=\int Q_\zeta\,Q(\dd\zeta)$
with $Q_\zeta=Q(\cdot\mid\cI)(\zeta)$, where $\cI$ is the invariant $\sigma$-field. Let $A\in\cI$. Choose local
functions $g_k$ with $\|\mathbf 1_A-g_k\|_{L^1(Q)}\le2^{-k}$, and $x_k\in\Z^2$ such that $g_k\circ\theta_{x_k}$
depends only on coordinates outside the box $\Lambda_k$. By the invariance of $A$ and $Q$,
$\|\mathbf 1_A-g_k\circ\theta_{x_k}\|_{L^1(Q)}\le2^{-k}$, so $\mathbf 1_A=\limsup_kg_k\circ\theta_{x_k}$ almost
surely, and the right side is measurable with respect to the coordinates outside every finite set. So
there is an event $A'$, measurable with respect to the coordinates outside every finite set, with
$Q(A\triangle A')=0$. Fix a finite $\Lambda$ and a bounded measurable $f$. Then
$\gb_\Lambda(\mathbf 1_{A'}f)=\mathbf 1_{A'}\gb_\Lambda f$, hence
\[
Q(\mathbf 1_A\,\gb_\Lambda f)=Q(\gb_\Lambda(\mathbf 1_{A'}f))=Q(\mathbf 1_Af).
\]
So $\E_Q[\gb_\Lambda f\mid\cI]=\E_Q[f\mid\cI]$, that is $Q_\zeta(\gb_\Lambda f)=Q_\zeta(f)$ for almost every $\zeta$.
Countably many $\Lambda$ and $f$ suffice.
\end{proof}

The first half of the argument shows that an invariant event is almost surely equal to an event that
is measurable with respect to the coordinates outside every finite set. It applies in the same way
to a probability measure that is invariant under a family of maps $\Theta_v$, $v$ in a lattice of full
rank, each of which sends functions of the coordinates in a window $W$ to functions of the
coordinates in $W+v$; this is the form used in Section~\ref{subsec:BKGamma}.

\subsection{Measurability of the lift}

\begin{proof}[Proof of Lemma~\ref{lem:lift}\textup{(i)}]
For $A\in\cA$ and each $N$, the map $\xi\mapsto\gamma_{\Lambda_N}(A\mid\psi^\xi)$ is measurable: $\psi^\xi(x)$ is
the sum of the gradients along a path from $0$ to $x$, and $\gamma_{\Lambda_N}(A\mid\varphi)$ depends on finitely
many values of $\varphi$. So condition~(1) defines a measurable set on which each $\xi\mapsto L(\xi)(A)$ is
measurable, and (2)--(4) are countably many measurable conditions on these numbers: $m(x)$ is a
measurable series, and $a$ is a lower limit of averages of the $m(x)$.

On the set given by~(1), the numbers $L(\xi)(A)$ are finitely additive and consistent, as limits of the
probability measures $\gamma_{\Lambda_N}(\cdot\mid\psi^\xi)$. These measures are carried by $\Omega$, so
$L(\xi)(\{\psi(x)=k,\ \psi(y)=k'\})=0$ when $|k'-k|>|x-y|_1$. Hence, once the value at one face is fixed,
the sums that relate the finite-dimensional distributions are finite sums, and with~(2) the
finite-dimensional distributions on any finite $W$ have total mass $1$. By Kolmogorov's extension
theorem they define a probability measure $L(\xi)$ on $\Z^F$. It is carried by $\Omega$: for each face
$x$ and $e\in\{e_1,e_2\}$, the countably many events $\{\psi(x)=k,\ \psi(x+e)=k'\}\in\cA$ with
$k'-k\notin\{0,1\}$ have probability $0$ under $\gamma_{\Lambda_N}(\cdot\mid\psi^\xi)$ for every $N$, hence under
$L(\xi)$. Then $\Xi$ is measurable, and so is $\hat\nu$, since
\[
\hat\nu(\xi)(A)=\sum_{j\in\Z}\ind{\lfloor a(L(\xi))\rfloor=j}\,L(\xi)(A+j)\qquad\text{for }A\in\cA .\qedhere
\]
\end{proof}


\begin{thebibliography}{99}
\phantomsection\addcontentsline{toc}{section}{\refname}

\bibitem{Aggarwal}
A.~Aggarwal.
\newblock Nonexistence and uniqueness for pure states of ferroelectric six-vertex models.
\newblock {\em Proc. Lond. Math. Soc. (3)}, 124(3):387--425, 2022.
\newblock \href{https://arxiv.org/abs/2004.13272}{arXiv:2004.13272}.

\bibitem{BGMT}
S.~Barbieri, R.~G\'omez, B.~Marcus, and S.~Taati.
\newblock Equivalence of relative {G}ibbs and relative equilibrium measures for actions of countable
  amenable groups.
\newblock {\em Nonlinearity}, 33(5):2409--2454, 2020.
\newblock \href{https://doi.org/10.1088/1361-6544/ab6a75}{doi:10.1088/1361-6544/ab6a75},
  \href{https://arxiv.org/abs/1809.00078}{arXiv:1809.00078}; section and theorem numbers refer to arXiv
  version~2.

\bibitem{BurtonKeane}
R.~M. Burton and M.~Keane.
\newblock Density and uniqueness in percolation.
\newblock {\em Comm. Math. Phys.}, 121(3):501--505, 1989.

\bibitem{CPST}
N.~Chandgotia, R.~Peled, S.~Sheffield, and M.~Tassy.
\newblock Delocalization of uniform graph homomorphisms from $\Z^2$ to $\Z$.
\newblock {\em Comm. Math. Phys.}, 387(2):621--647, 2021.
\newblock \href{https://doi.org/10.1007/s00220-021-04181-0}{doi:10.1007/s00220-021-04181-0},
  \href{https://arxiv.org/abs/1810.10124}{arXiv:1810.10124}; section numbers refer to arXiv version~4.

\bibitem{DKLM}
H.~Duminil-Copin, K.~K. Kozlowski, P.~Lammers, and I.~Manolescu.
\newblock Gaussian free field convergence of the six-vertex model with $-1\le\Delta\le-\frac12$.
\newblock Preprint, \href{https://arxiv.org/abs/2603.06268}{arXiv:2603.06268}, 2026.

\bibitem{DKMO}
H.~Duminil-Copin, A.~Karrila, I.~Manolescu, and M.~Oulamara.
\newblock Delocalization of the height function of the six-vertex model.
\newblock {\em J. Eur. Math. Soc.}, 26(11):4131--4190, 2024.
\newblock \href{https://doi.org/10.4171/JEMS/1436}{doi:10.4171/JEMS/1436},
  \href{https://arxiv.org/abs/2012.13750}{arXiv:2012.13750}.

\bibitem{DRT}
H.~Duminil-Copin, A.~Raoufi, and V.~Tassion.
\newblock Sharp phase transition for the random-cluster and {P}otts models via decision trees.
\newblock {\em Ann. of Math. (2)}, 189(1):75--99, 2019.
\newblock \href{https://doi.org/10.4007/annals.2019.189.1.2}{doi:10.4007/annals.2019.189.1.2},
  \href{https://arxiv.org/abs/1705.03104}{arXiv:1705.03104}; theorem and page numbers refer to arXiv
  version~2.

\bibitem{EdwardsSokal}
R.~G. Edwards and A.~D. Sokal.
\newblock Generalization of the {F}ortuin--{K}asteleyn--{S}wendsen--{W}ang representation and {M}onte
  {C}arlo algorithm.
\newblock {\em Phys. Rev. D}, 38:2009--2012, 1988.

\bibitem{FerrariSpohn}
P.~L. Ferrari and H.~Spohn.
\newblock Domino tilings and the six-vertex model at its free fermion point.
\newblock {\em J. Phys. A: Math. Gen.}, 39(33):10297--10306, 2006.
\newblock \href{https://doi.org/10.1088/0305-4470/39/33/003}{doi:10.1088/0305-4470/39/33/003},
  \href{https://arxiv.org/abs/cond-mat/0605406}{arXiv:cond-mat/0605406}.

\bibitem{FKG}
C.~M. Fortuin, P.~W. Kasteleyn, and J.~Ginibre.
\newblock Correlation inequalities on some partially ordered sets.
\newblock {\em Comm. Math. Phys.}, 22:89--103, 1971.

\bibitem{Georgii}
H.-O. Georgii.
\newblock {\em Gibbs measures and phase transitions}, volume~9 of {\em de Gruyter Studies in
  Mathematics}.
\newblock Walter de Gruyter \& Co., Berlin, 1988.

\bibitem{GMT}
A.~Giuliani, V.~Mastropietro, and F.~L. Toninelli.
\newblock Non-integrable dimers: universal fluctuations of tilted height profiles.
\newblock {\em Comm. Math. Phys.}, 377(3):1883--1959, 2020.
\newblock \href{https://doi.org/10.1007/s00220-020-03760-x}{doi:10.1007/s00220-020-03760-x},
  \href{https://arxiv.org/abs/1904.07526}{arXiv:1904.07526}; section and theorem numbers refer to arXiv
  version~3.

\bibitem{GlazmanPeled}
A.~Glazman and R.~Peled.
\newblock On the transition between the disordered and antiferroelectric phases of the 6-vertex model.
\newblock {\em Electron. J. Probab.}, 28:1--53, 2023.
\newblock \href{https://doi.org/10.1214/23-EJP980}{doi:10.1214/23-EJP980},
  \href{https://arxiv.org/abs/1909.03436}{arXiv:1909.03436}; theorem numbers refer to arXiv version~3.

\bibitem{Harris}
T.~E. Harris.
\newblock A lower bound for the critical probability in a certain percolation process.
\newblock {\em Proc. Cambridge Philos. Soc.}, 56(1):13--20, 1960.

\bibitem{KOS}
R.~Kenyon, A.~Okounkov, and S.~Sheffield.
\newblock Dimers and amoebae.
\newblock {\em Ann. of Math. (2)}, 163(3):1019--1056, 2006.
\newblock \href{https://doi.org/10.4007/annals.2006.163.1019}{doi:10.4007/annals.2006.163.1019},
  \href{https://arxiv.org/abs/math-ph/0311005}{arXiv:math-ph/0311005}; theorem numbers refer to arXiv
  version~1.

\bibitem{LammersTassy}
P.~Lammers and M.~Tassy.
\newblock Macroscopic behavior of {L}ipschitz random surfaces.
\newblock {\em Probab. Math. Phys.}, 5(1):177--267, 2024. \href{https://arxiv.org/abs/2004.15025}{arXiv:2004.15025};
  theorem numbers refer to arXiv version~1.

\bibitem{P26}
Y.~R. Pei.
\newblock Closing the identification step in the {GFF} limit: Uniqueness of the zero-slope six-vertex
  phase for $-1\le\Delta<\frac12$.
\newblock Preprint, Zenodo, November 2026.
\newblock \href{https://doi.org/10.5281/zenodo.24117031}{doi:10.5281/zenodo.24117031}.

\bibitem{Ryan}
K.~Ryan.
\newblock The spin-1/2 {H}eisenberg {XXZ} chain and the {L}orentz mirror model with loop weight~$2$.
\newblock Preprint, \href{https://arxiv.org/abs/2608.21306}{arXiv:2608.21306}, 2026.

\bibitem{Sheffield}
S.~Sheffield.
\newblock Random surfaces.
\newblock {\em Ast\'erisque}, 304, 2005. \href{https://arxiv.org/abs/math/0304049}{arXiv:math/0304049}; page and
  theorem numbers refer to arXiv version~3.

\end{thebibliography}
\end{document}